\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,booktabs,tabularx,array,graphicx,placeins,enumitem,needspace}
\usepackage[margin=1in]{geometry}
\setlist{topsep=3pt,itemsep=2pt,parsep=0pt,leftmargin=1.8em}
\usepackage{xurl}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}

\hypersetup{
  pdftitle={Katok's Entropy Rigidity Conjecture Holds for All Closed Anosov Manifolds Without Curvature Assumptions},
  pdfauthor={Dave Goel}
}

\numberwithin{equation}{section}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\newtheorem{question}[theorem]{Open Question}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\dimen\footins=9.2in
\skip\footins=6pt plus 4pt minus 2pt

\allowdisplaybreaks
\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}

\newcommand{\HR}{\mathbb{H}_{\mathbb{R}}}
\newcommand{\HC}{\mathbb{H}_{\mathbb{C}}}
\newcommand{\HH}{\mathbb{H}_{\mathbb{H}}}
\newcommand{\HO}{\mathbb{H}_{\mathbb{O}}}
\DeclareMathOperator{\Vol}{Vol}
\DeclareMathOperator{\Isom}{Isom}
\DeclareMathOperator{\Hom}{Hom}

\DeclareMathOperator{\Hess}{Hess}
\DeclareMathOperator{\Jac}{Jac}
\DeclareMathOperator{\tr}{tr}

\DeclareMathOperator{\diam}{diam}
\DeclareMathOperator{\Length}{Length}

\title[Katok's Entropy Rigidity Conjecture Without Curvature Assumptions]{Katok's Entropy Rigidity Conjecture Holds for All\\Closed Anosov Manifolds Without Curvature Assumptions}
\author{Dave Goel}

\begin{document}

\maketitle
\thispagestyle{empty}

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25323665}{December 17, 2026, 21:10 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/DJOJD.YTFGL}{mathpreprints.org/DJOJD.YTFGL}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
In 1982 Katok conjectured that a closed negatively curved manifold is locally symmetric if its Liouville measure has maximal entropy. OpenAI (2026) proved this in every dimension at least three. Building on that proof, we show that negative curvature can be replaced by the Anosov property of the geodesic flow. For a closed Riemannian manifold of dimension at least three with Anosov geodesic flow, the Liouville entropy equals the topological entropy if and only if the metric is locally symmetric of negative curvature. For reversible Finsler metrics in the same setting, equality holds if and only if the geodesic flow is smoothly conjugate, as a contact flow, to that of such a locally symmetric manifold. The Finsler metric itself need not be Riemannian: following Abbondandolo, Alves, Sa\u{g}lam, and Schlenk, we give explicit infinite-dimensional families of examples. In this setting, the topological entropy of every reversible Finsler metric is the growth rate of volume in the universal cover.\footnotemark[2]
\end{abstract}
\footnotetext[1]{Public chronology (UTC):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]
\item \textbf{2026-12-17, 21:10 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25323665}{doi:10.5281/zenodo.25323665} (latest \href{https://doi.org/10.5281/zenodo.25323664}{25323664}) $\cdot$ \href{https://github.com/david44hello/paper_katok-entropy-rigidity-anosov-manifolds/tree/v1}{GitHub v1} $\cdot$ \href{https://mathpreprints.org/DJOJD.YTFGL/mv1/}{MathPreprints} $\cdot$ \href{https://hexagonmath.org/2612.03674}{Hexagon 2612.03674}
\item \textbf{2026-12-22, 22:15 UTC} --- v2: \href{https://doi.org/10.5281/zenodo.25544513}{doi:10.5281/zenodo.25544513} $\cdot$ \href{https://github.com/david44hello/paper_katok-entropy-rigidity-anosov-manifolds/tree/v2}{GitHub v2}
\end{itemize}}
\footnotetext[2]{Lean~4 source: \url{https://github.com/david44hello/paper_katok-entropy-rigidity-anosov-manifolds/tree/v1/lean} (checked with \texttt{lake comparator} using \texttt{nanoda}~0.4.32). The 13 checked statements are supporting steps only. For the barycenter construction of Appendix~C, they are inequality~(C.9); for $\HR^n$, $\HC^m$, and $\HH^m$, the bound~(C.8) at one point with its equality case, given~(C.7), the formula for $K$, and that $A$ and $H$ are positive definite; and, in this equality case, the almost-everywhere identity used for~(1.8). For~(1.10), it is the step from the limit law to small intervals, without the rescaling by $\sqrt{T}$. For Section~6, they are the values of $\Lambda$, the derivative in~(6.4), and an explicit solution of the scalar equation before~(6.6) with the third derivative computed from it. All proofs use only Lean's three standard axioms. Theorems~1.1, 1.2, 1.3, and~1.5 and Corollary~1.4 are not formalized in Lean. In the Lean files, (C.7)--(C.9) carry the numbers (7.7)--(7.9) of version~1.}

\section{Introduction}\label{sec:intro}

The geodesic flow of a closed Riemannian manifold has two natural entropies. The topological entropy $h_{\mathrm{top}}$ is the exponential growth rate of the number of orbits that can be told apart at a fixed scale. The Liouville entropy $h_{m_L}$ is the entropy of the invariant probability measure $m_L$ that the metric itself defines. The variational principle gives
\[
  h_{m_L}(\phi_1) \le h_{\mathrm{top}}(\phi_1).
\]
On a closed locally symmetric manifold of negative curvature the two numbers are equal. In 1982 Katok~\cite[p.~347]{Kat82} conjectured that, among closed manifolds of negative curvature, equality holds only there. This is Conjecture~5.3.1 in the problem collection of Burns and Matveev~\cite{BM21}.

\begin{figure}[t!]
  \centering
  \includegraphics[width=\textwidth]{figs/fig1_entropy_gap.pdf}
  \caption{The entropy gap $h_{\mathrm{top}} - h_{m_L} \ge 0$ on a closed manifold $M$ of dimension $n \ge 3$ that carries a locally symmetric metric $g_0$ of negative curvature. Metrics are taken up to isometry and with the Holmes--Thompson volume of $g_0$. \textbf{(a)}~In negative curvature the gap vanishes only at $g_0$~\cite{Ope26}, and it also vanishes for Finsler metrics whose flow is conjugate to that of $g_0$~\cite{AASS23}. \textbf{(b)}~It is positive for all other reversible Finsler metrics on $M$ with Anosov flow (Theorems~\ref{thm:finsler-rigidity} and~\ref{thm:riem}). In the hatched regions on the right, the question was settled only for Riemannian metrics with $K < 0$. The picture is schematic: only the sign and the zeros of the gap are meaningful.}
  \label{fig:landscape}
\end{figure}

Katok proved the conjecture for surfaces, and for metrics conformal to a locally symmetric one~\cite[Corollaries~2.5 and~3.3]{Kat82}. Flaminio~\cite{Fla95} proved an infinitesimal version at real hyperbolic metrics, and Humbert~\cite{Hum26} proved the conjecture for all metrics near a real or complex hyperbolic one. For flows on closed three-manifolds, Foulon~\cite{Fou01} treated contact Anosov flows, up to finite covers, and De Simoi, Leguil, Vinhage, and Yang~\cite{DLVY20} treated all Anosov flows that preserve a smooth volume. For closed manifolds of negative curvature and dimension $n \ge 3$ the conjecture was proved by OpenAI~\cite{Ope26}.

In this paper we remove the curvature assumption. We assume only that the geodesic flow is \emph{Anosov}, that is, uniformly hyperbolic. Negative curvature implies this property, but the converse fails. Eberlein~\cite{Ebe73} deformed a hyperbolic metric so that it became flat on a small disk while its flow stayed Anosov, and a further small perturbation creates some positive curvature. In fact, a small ball around any point of any Riemannian manifold embeds isometrically into a closed Anosov manifold of the same dimension, by a theorem of Chen, Erchenko, and Gogolev~\cite{CEG23}. The curvature of an Anosov manifold can therefore have either sign.

Our main result for Riemannian metrics is the following (Theorem~\ref{thm:riem}): \emph{a closed Riemannian manifold of dimension $n \ge 3$ with Anosov geodesic flow satisfies $h_{m_L} = h_{\mathrm{top}}$ if and only if it is locally symmetric of negative curvature.} In particular, $h_{m_L} < h_{\mathrm{top}}$ whenever such a manifold has a tangent plane of curvature $K \ge 0$. So negative curvature enters Katok's problem only through the Anosov property. We deduce the theorem from a more general theorem on reversible Finsler metrics (Theorem~\ref{thm:finsler-rigidity}). In the Finsler setting the flow is rigid but the metric is not (Theorem~\ref{thm:nonisom}). Figure~\ref{fig:landscape} and Table~\ref{tab:overview} compare these results with earlier work.

The idea of the proof is as follows. If the two entropies agree, then the flow multiplies certain volume forms transverse to the stable and unstable leaves by factors that are the same at every point. By the analysis of~\cite{Ope26}, this leaves two possibilities. Either the stable and unstable bundles are smooth, or there is a one-parameter family of geodesics that would have to converge and to diverge at the same time. In negative curvature, the convexity of Busemann functions excludes the second case. We exclude it by the triangle inequality, which needs no curvature assumption. If the bundles are smooth, then by a theorem of Benoist, Foulon, and Labourie~\cite{BFL92} the flow is the geodesic flow of a locally symmetric manifold up to a change of time. Entropy equality excludes this change. The proof uses most of Sections~3--8 of~\cite{Ope26} as input, and the end of this section says what is used and what is new.

\begin{table}[t]
\centering
\caption{What was known about entropy equality, and what is proved here. All manifolds are closed.}
\label{tab:overview}
\footnotesize
\setlength{\tabcolsep}{5pt}
\begin{tabularx}{\textwidth}{>{\raggedright\arraybackslash}p{3.6cm} >{\raggedright\arraybackslash}X >{\raggedright\arraybackslash}X}
\toprule
\textbf{Setting} & \textbf{Known before} & \textbf{This paper} \\
\midrule
Riemannian surfaces, Anosov & The flow is algebraic up to conjugacy~\cite{Fou01,DLVY20}; constant curvature if there are no focal points~\cite{Kat82} & Constant curvature in all cases, by a short argument from known results (Remark~\ref{rem:surfaces}) \\
\addlinespace
Riemannian, $n \ge 3$, $K < 0$ & Locally symmetric: conformal classes~\cite{Kat82}; near hyperbolic metrics~\cite{Hum26}; all metrics~\cite{Ope26} & --- (our proof builds on~\cite{Ope26}) \\
\addlinespace
Riemannian, $n \ge 3$, Anosov & Open & Locally symmetric (Theorem~\ref{thm:riem}); also for orbifolds finitely covered by a manifold (Corollary~\ref{cor:orbifold}) \\
\addlinespace
Reversible Finsler, $n \ge 3$, Anosov & The flow: open. Non-Riemannian examples with equality~\cite{AASS23} & The flow is conjugate to a locally symmetric one (Theorem~\ref{thm:finsler-rigidity}); explicit families of examples (Theorem~\ref{thm:nonisom}) \\
\addlinespace
Volume growth: is $h_{\mathrm{vol}} = h_{\mathrm{top}}$? & Yes for Riemannian metrics without conjugate points~\cite{Man79,FM82} and Finsler metrics of nonpositive flag curvature~\cite{Egl97,Bar17} & Yes for reversible Finsler metrics with Anosov flow (Theorem~\ref{thm:thermo}) \\
\bottomrule
\end{tabularx}
\end{table}

\subsection*{Setting}
Let $M$ be a closed connected smooth manifold of dimension $n \ge 3$ with a smooth strongly convex reversible Finsler metric $F : TM \to [0, \infty)$. Thus $F$ is smooth on $TM \setminus 0$, positively homogeneous of degree one, and symmetric, $F(x, -v) = F(x, v)$, and its fiber Hessian $\partial_{vv}^2(\tfrac{1}{2} F^2)$ is positive definite on $TM \setminus 0$. Every Riemannian metric is an example.

We work on the unit cotangent bundle $\Sigma = S_F^* M = \{(x, p) \in T^* M : F^*(x, p) = 1\}$, where $F^*$ is the dual norm. It is the level $H = \tfrac{1}{2}$ of the Hamiltonian $H(x, p) = \tfrac{1}{2} F^*(x, p)^2$. Let $\alpha = p\,dx|_{\Sigma}$ be the tautological contact form, and let $X = X_H|_{\Sigma}$ be its Reeb field. The flow $\phi_t$ of $X$ is the unit-speed geodesic flow. We write $\iota(x, p) = (x, -p)$ for the flip, and $m_L$ for the Liouville measure, the probability measure proportional to $|\alpha \wedge (d\alpha)^{n-1}|$. Entropies use natural logarithms.

Two volumes appear below. Let $\omega_n$ be the volume of the Euclidean unit ball in $\R^n$. In linear coordinates on $T_xM$ and dual coordinates on $T_x^*M$, let $K_x$ and $K_x^\circ$ be the unit balls of $F$ and $F^*$. The Holmes--Thompson volume $\Vol_{\mathrm{HT}}$ has density $|K_x^\circ| / \omega_n$, and the Busemann--Hausdorff volume $\Vol_{\mathrm{BH}}$ has density $\omega_n / |K_x|$. Both equal the Riemannian volume if $F$ is Riemannian.

We measure the expansion along closed geodesics and the growth of volume in the universal cover. Let $E^u$ be the strong unstable bundle of the flow. For a closed geodesic $\gamma$ of length $\ell(\gamma)$, the expansion of unstable volume along $\gamma$ is measured by
\begin{equation}\label{eq:Agamma}
  A(\gamma) := \log\bigl|\det\bigl(D\phi_{\ell(\gamma)}|_{E^u}\bigr)\bigr|.
\end{equation}
For a smooth positive volume lifted to the universal cover $\widetilde{M}$ and $o \in \widetilde{M}$, the volume entropy is
\begin{equation}\label{eq:hvol}
  h_{\mathrm{vol}}(F) := \lim_{R \to \infty} \frac{1}{R} \log \Vol\bigl(B_F(o, R)\bigr).
\end{equation}
Theorem~\ref{thm:thermo} shows that the limit exists and does not depend on the volume or on $o$.

\subsection*{Results}
We begin with Finsler metrics, because the Riemannian theorem follows from this case.

\begin{theorem}[Reversible Finsler metrics]\label{thm:finsler-rigidity}
Let $(M, F)$ be a closed connected smooth strongly convex reversible Finsler manifold of dimension $n \ge 3$ whose unit-speed geodesic flow $\phi_t$ on $\Sigma = S_F^* M$ is Anosov. Then
\begin{equation}\label{eq:ent-eq}
  h_{m_L}(\phi_1) = h_{\mathrm{top}}(\phi_1)
\end{equation}
holds if and only if there exist a closed connected negatively curved rank-one locally symmetric Riemannian manifold $(M_0, g_0)$ (with universal cover isometric to $\HR^n$, $\HC^m$, $\HH^m$, or $\HO^2$ at an appropriate constant overall scale) and a $C^\infty$ diffeomorphism $\Psi : S_F^* M \to S_{g_0}^* M_0$ such that
\begin{equation}\label{eq:strict-conj}
  \Psi \circ \phi_t^F = \phi_t^{g_0} \circ \Psi \quad \text{for all } t \in \R, \qquad \text{and} \qquad \Psi^* \alpha_{g_0} = \alpha_F.
\end{equation}
In particular, under~\eqref{eq:ent-eq} the Holmes--Thompson volume of $(M, F)$ equals $\Vol(M_0, g_0)$, and the marked length spectra of $(M, F)$ and $(M_0, g_0)$ coincide under the induced isomorphism $\Psi_* : \pi_1(M) \xrightarrow{\sim} \pi_1(M_0)$.
\end{theorem}

We call a diffeomorphism as in~\eqref{eq:strict-conj} a \emph{strict contact conjugacy}. Theorem~\ref{thm:finsler-rigidity} needs no finite cover of $M$.

The next theorem, proved in Section~\ref{sec:nonisom}, shows that the conclusion of Theorem~\ref{thm:finsler-rigidity} cannot be improved to an isometry. The \emph{Cartan tensor} of $F$ is $C = \tfrac{1}{2} D_v^3(\tfrac{1}{2} F^2)$. It vanishes if and only if $F$ is Riemannian. The examples $F_b$ depend on an arbitrary small odd function $b$ on a sphere. One component of the Cartan tensor of $F_b$ determines $b$, so different functions lead to different metrics.

\begin{theorem}[The metric need not be Riemannian]\label{thm:nonisom}
\leavevmode
\begin{enumerate}
  \item Let $(M_0, g_0)$ be a closed connected negatively curved rank-one locally symmetric Riemannian manifold of dimension $n \ge 3$, and fix normal coordinates centered at $x_0 = 0 \in M_0$. There exist an open $C^3$-neighborhood $\mathcal{U}$ of $0$ in the space $C^\infty_{\mathrm{odd}}(S^{n-2})$ of smooth odd functions on $S^{n-2}$, and an injective map $b \mapsto F_b$ from $\mathcal{U}$ into the smooth strongly convex reversible Anosov Finsler metrics on $M_0$ with $F_0 = g_0$, such that the following holds. Every $F_b$ is strictly contact $C^\infty$-conjugate to $(S_{g_0}^* M_0, \alpha_{g_0}, \phi_t^{g_0})$, satisfies $h_{m_L}(F_b) = h_{\mathrm{top}}(F_b)$, and has the marked length spectrum and the Holmes--Thompson volume of $(M_0, g_0)$. Its Cartan tensor $C_b = \tfrac{1}{2} D_v^3(\tfrac{1}{2} F_b^2)$ has the prescribed component
  \begin{equation}\label{eq:cartan-exact}
    (C_b)_{111}\bigl(0, (1, \omega)\bigr) = -3 b(\omega) \qquad \text{for all } \omega \in S^{n-2}
  \end{equation}
  at $x_0$. In particular, for every $b \neq 0$ the metric $F_b$ is not Riemannian, and
  \begin{equation}\label{eq:vol-sep}
    \Vol_{\mathrm{HT}}(M_0, F_b) < \Vol_{\mathrm{BH}}(M_0, F_b).
  \end{equation}
  \item \emph{(Dur\'an~\cite{Dur98})} Every closed connected smooth strongly convex reversible Finsler manifold $(M, F)$ satisfies $\Vol_{\mathrm{HT}}(M, F) \le \Vol_{\mathrm{BH}}(M, F)$, with equality if and only if $F$ is Riemannian.
\end{enumerate}
\end{theorem}

For Riemannian metrics, the metric is determined as well, and so is the conjugacy.

\begin{theorem}[Riemannian metrics]\label{thm:riem}
Let $(M, g)$ be a closed connected smooth Riemannian manifold of dimension $n \ge 3$ whose geodesic flow $\phi_t$ is Anosov, with no assumption on the sign of sectional curvature. Then
\begin{equation}\label{eq:riem-sym}
  h_{m_L}(\phi_1) = h_{\mathrm{top}}(\phi_1) \iff \nabla_g R_g = 0,
\end{equation}
equivalently $(M, g)$ is locally isometric, up to scale, to a rank-one symmetric space of noncompact type ($\HR^n$, $\HC^m$, $\HH^m$, or $\HO^2$). When equality holds, the strict contact conjugacy $\Psi : S_g^* M \to S_{g_0}^* M_0$ of Theorem~\ref{thm:finsler-rigidity} has the form
\begin{equation}\label{eq:exact-marking}
  \Psi = \phi_{\tau_0}^{g_0} \circ P_\#, \qquad P_\#(x, p) := \bigl(P(x),\, (DP_x^{-1})^* p\bigr),
\end{equation}
for an isometry $P : (M, g) \to (M_0, g_0)$ and a constant $\tau_0 \in \R$.
\end{theorem}

\begin{corollary}[Orbifolds]\label{cor:orbifold}
Let $(O, g)$ be a closed connected smooth Riemannian orbifold of dimension $n \ge 3$ that admits a finite smooth Riemannian manifold cover $\Pi : (M, \tilde{g}) \to (O, g)$. Assume the geodesic flow of $(M, \tilde{g})$ is Anosov, and take the orbifold geodesic flow on $O$ to be its finite quotient. Then $h_{m_L}(\phi_1) = h_{\mathrm{top}}(\phi_1)$ holds on $(O, g)$ if and only if $(O, g)$ is a locally symmetric Riemannian orbifold of strictly negative curvature.
\end{corollary}

The last theorem, proved in Section~\ref{sec:thermo}, expresses entropy equality through volume growth and through closed geodesics. Let $\mu_{\mathrm{BM}}$ be the Bowen--Margulis measure, the unique measure of maximal entropy of $\phi_t$. For $T, \Delta > 0$ let $\mathcal{P}^*(T, \Delta)$ be the finite set of prime closed orbits $\gamma$ with $T < \ell(\gamma) \le T + \Delta$. It is nonempty for all large $T$. Let $\mu_{T, \Delta}^*$ be the probability measure on this set that gives all orbits the same weight. The theorem contains a dichotomy. Either $A(\gamma)$ is proportional to the length for all closed geodesics, or its values spread out on the scale $\sqrt{T}$. In the second case, only a vanishing proportion of the closed geodesics of length about $T$ have a value of $A$ within $o(\sqrt{T})$ of any given number.

\begin{theorem}[Volume growth and closed geodesics]\label{thm:thermo}
Let $(M, F)$ and $\phi_t$ be as in Theorem~\textup{\ref{thm:finsler-rigidity}}.
\begin{enumerate}
  \item The limit $h_{\mathrm{vol}}(F)$ in~\eqref{eq:hvol} exists, does not depend on the lifted volume or on $o$, and satisfies $h_{\mathrm{vol}}(F) = h_{\mathrm{top}}(\phi_1) > 0$.
  \item The following conditions are equivalent:
  \begin{enumerate}[label=(\roman*)]
    \item $h_{m_L}(\phi_1) = h_{\mathrm{top}}(\phi_1)$;
    \item $h_{m_L}(\phi_1) = h_{\mathrm{vol}}(F)$;
    \item $m_L = \mu_{\mathrm{BM}}$;
    \item there is a number $c$ such that $A(\gamma) = c\,\ell(\gamma)$ for every closed geodesic $\gamma$;
    \item there is a strict contact conjugacy from $\phi_t$ to the geodesic flow of a closed negatively curved rank-one locally symmetric Riemannian manifold (if $F = g$ is Riemannian, this is equivalent to $\nabla_g R_g = 0$).
  \end{enumerate}
  \item Suppose that these conditions fail. Then there are numbers $c$ and $\sigma > 0$ such that, for every $\Delta > 0$ and as $T \to \infty$,
  \begin{equation}\label{eq:clt-orbits}
    \frac{A(\gamma) - c\,\ell(\gamma)}{\sqrt{T}} \;\longrightarrow\; \mathcal{N}(0, \sigma^2) \quad \text{in distribution under } \mu_{T, \Delta}^*.
  \end{equation}
  In particular, for every $r(T) = o(\sqrt{T})$,
  \begin{equation}\label{eq:subdiff-zero}
    \lim_{T \to \infty} \sup_{a \in \R} \mu_{T, \Delta}^*\bigl(\{\gamma \in \mathcal{P}^*(T, \Delta) : |A(\gamma) - a| \le r(T)\}\bigr) = 0.
  \end{equation}
\end{enumerate}
\end{theorem}

Theorem~\ref{thm:weighted} in Appendix~\ref{app:thermo} is a stronger form with weights on the closed geodesics.

\subsection*{Outline of the proof}
At each point of $\Sigma$, the directions transverse to the flow split into $E^s \oplus E^u$, the directions that the flow contracts and expands. These bundles are in general only H\"older continuous. By a theorem of Benoist, Foulon, and Labourie~\cite{BFL92}, a contact Anosov flow with smooth $E^s$ and $E^u$ is essentially the geodesic flow of a locally symmetric space. So the goal is to show that entropy equality makes these bundles smooth. Then we identify the flow and the metric.

\emph{Entropy gives transported volumes (Section~\ref{sec:prelim}).} Let $J : \Sigma \to \R$ be the infinitesimal rate at which the flow expands volume in $E^u$. If $h_{m_L} = h_{\mathrm{top}} = h$, then $J$ differs from the constant $h$ by a flow derivative. From this we construct two continuous $(n-1)$-forms $u$ and $w$ with $\phi_t^* u = e^{-ht} u$ and $\phi_t^* w = e^{ht} w$. The form $u$ vanishes as soon as one of its arguments lies in $E^u$, and $w$ does so for $E^s$. The factors $e^{-ht}$ and $e^{ht}$ do not depend on the point of $\Sigma$. Nonzero forms with these properties exist only if the entropies agree, and they impose strong relations on the Taylor coefficients of the stable and unstable leaves.

\emph{Geometry at infinity without curvature (Section~\ref{sec:endpoints}).} Each weak stable leaf projects diffeomorphically onto the universal cover and is, up to sign, the graph of the differential of a Busemann function $b_\eta$. Exactly one geodesic joins any two distinct points at infinity, and it depends continuously on them. In negative curvature one uses the convexity of Busemann functions. We need only the triangle inequality: the sum $b_\zeta + b_\eta$ takes its minimum along the geodesic from $\zeta$ to $\eta$.

\emph{Smoothness of the splitting (Section~\ref{sec:smooth}).} The formal analysis in~\cite{Ope26} of the forms $u$ and $w$ leaves two alternatives for the Taylor coefficients of the leaves. One of them produces a curve of geodesics that would have to converge and to diverge at the same time, which the geometry of Section~\ref{sec:endpoints} excludes. In the other case we find smooth coordinates, and hence smooth bundles.

\emph{The flow (Section~\ref{sec:classify}).} In the theorem of~\cite{BFL92}, the time of the locally symmetric flow may still be changed by a homomorphism $c : \pi_1(M_0) \to \R$. Entropy equality makes the unstable volume grow at the same rate along all closed orbits. We compare a closed orbit with the one in the inverse class and conclude that $c = 0$.

\emph{The metric (Section~\ref{sec:barycenter}).} If $F$ is Riemannian, then the entropies and the volumes of $(M, g)$ and of the symmetric space agree, and by the rigidity theorem of Besson, Courtois, and Gallot~\cite{BCG95} the two manifolds are isometric. The conjugacy and the isometry send each geodesic of $\widetilde{M}$ to geodesics at bounded distance from each other, and~\eqref{eq:exact-marking} follows. Appendix~\ref{app:visual} contains a second proof, which constructs the isometry by barycenters.

\subsection*{Relation to earlier work}
The proof of Theorem~\ref{thm:smooth}, on the smoothness of the stable and unstable bundles, uses most of Sections~3--8 of OpenAI's preprint~\cite{Ope26}. We replace each step there that needs negative curvature, and Appendix~\ref{app:trace} lists these replacements. Theorems~\ref{thm:finsler-rigidity} and~\ref{thm:riem}, Corollary~\ref{cor:orbifold}, and condition~(v) of Theorem~\ref{thm:thermo} therefore depend on~\cite{Ope26} in the direction from entropy equality to symmetry. Theorem~\ref{thm:nonisom} and the other parts of Theorem~\ref{thm:thermo} do not. The new steps are the geometry at infinity for reversible Anosov Finsler metrics (Section~\ref{sec:endpoints}), the coordinates that replace Jacobi fields (Appendix~\ref{app:trace}), and the use of entropy to show that $c = 0$ (Section~\ref{sec:classify}). The comparison of a closed orbit with the inverse class is already in~\cite[Lemma~7.5.2]{BFL92} and~\cite[Section~9]{Ope26}.

The construction in Theorem~\ref{thm:nonisom}(1) is that of Abbondandolo, Alves, Sa\u{g}lam, and Schlenk~\cite[Appendix~D, pp.~82--83]{AASS23}. They realize every centrally symmetric hypersurface that is $C^3$-close to a given unit cosphere by a reversible metric with conjugate geodesic flow, and they note that entropy, marked length spectrum, and Holmes--Thompson volume are preserved. We use a homogeneous version, which makes one family explicit, and we compute a component of its Cartan tensor.

For Riemannian metrics, part~(1) of Theorem~\ref{thm:thermo} is due to Manning~\cite{Man79} in nonpositive curvature and to Freire and Ma\~n\'e~\cite{FM82} for all metrics without conjugate points, hence for all Anosov metrics. For Finsler metrics of nonpositive flag curvature see Egloff~\cite{Egl97} and~\cite[Theorem~15]{Bar17}. The authors of~\cite{AASS23} write in their Remarks~A.6 that it is not known if the theorem of Freire and Ma\~n\'e extends to Finsler metrics, and they thank Barthelm\'e for pointing out this problem. Part~(1) gives a positive answer for reversible metrics with Anosov flow.

In part~(2), the equivalence of (i), (iii), and (iv) is standard thermodynamic formalism~\cite{PP90}. Part~(3) follows from the central limit theorem of Cantrell and Sharp~\cite{CS21} for closed orbits, which Dilsavor and Marshall Reber~\cite{DMR23} extended to weights with positive pressure. We use their version. In Theorem~\ref{thm:weighted} we reach arbitrary pressure by adding a constant to the potential, as in~\cite[p.~7]{DMR23}, and by subdividing the window of lengths.

\begin{remark}[Surfaces]\label{rem:surfaces}
In dimension two, Katok~\cite[Corollary~3.3]{Kat82} proved the conjecture for metrics without focal points. Metrics with Anosov geodesic flow can have focal points~\cite{Gul75}, but known results still give the conclusion for every closed Anosov surface. If $a$ is the area, then the Riccati equation and the Gauss--Bonnet theorem give $h_{m_L}(\phi_1)^2 \le -2\pi\chi(M)/a$, and $h_{\mathrm{top}}(\phi_1)^2 \ge -2\pi\chi(M)/a$ with equality only in constant curvature~\cite[Theorem~3.1]{Kat82}. Appendix~\ref{app:prelim} contains the details.
\end{remark}

\FloatBarrier
\section{Preliminaries}\label{sec:prelim}

This section collects what we need about Anosov geodesic flows: the position of $E^s$ and $E^u$ relative to the fibers of $\Sigma \to M$, the regularity of the foliations, and two volume forms that entropy equality provides. Throughout Sections~\ref{sec:prelim}--\ref{sec:classify}, $(M, F)$ is as in Theorem~\ref{thm:finsler-rigidity}, and $m = n - 1$. We keep the notation of Section~\ref{sec:intro}. On $N = T^* M \setminus 0$ let $\lambda = p\,dx$ and $\omega = d\lambda$. The Hamiltonian $H = \tfrac{1}{2}(F^*)^2$ is smooth on $N$, fiber-convex ($\partial_{pp}^2 H > 0$), positively $2$-homogeneous, and even. By Euler's theorem $\lambda(X_H) = 2H = 1$ on $\Sigma$. Since $\iota_{X_H}\omega = -dH$ vanishes on $T\Sigma$, the field $X = X_H|_{\Sigma}$ is indeed the Reeb field of $\alpha = \lambda|_{\Sigma}$. Hence $\phi_t$ preserves $\alpha$, $d\alpha$, and $m_L$. The flip $\iota$ preserves $\Sigma$ and $m_L$, satisfies $\iota^*\alpha = -\alpha$, and conjugates $\phi_t$ to $\phi_{-t}$.

Because $\phi_t$ is Anosov on compact $\Sigma$, there is a continuous $D\phi_t$-invariant splitting $T\Sigma = E^s \oplus \R X \oplus E^u$ with uniform exponential contraction on $E^s$ in positive time and on $E^u$ in negative time. Since the flow preserves $\alpha$ and $d\alpha$, these forms vanish on $E^s$ and on $E^u$. Hence $\ker\alpha = E^s \oplus E^u$, and both summands are Lagrangian subbundles of $(\ker\alpha, d\alpha)$, of dimension $m$.

\begin{proposition}[Transversality and conjugate points]\label{prop:trans}
Let $V = \ker(d\pi) \subset T(T^* M \setminus 0)$ be the full vertical Lagrangian subbundle of $(T^* M \setminus 0, \omega)$. For every $z \in \Sigma$,
\begin{equation}\label{eq:vert-trans}
  \bigl(E_z^s \oplus \R X(z)\bigr) \cap V_z = \{0\} \qquad \text{and} \qquad \bigl(E_z^u \oplus \R X(z)\bigr) \cap V_z = \{0\}.
\end{equation}
Thus $d\pi : E_z^i \oplus \R X(z) \to T_{\pi(z)} M$ ($i = s, u$) are linear isomorphisms with uniformly bounded inverses on $\Sigma$, $\Sigma$ has no conjugate points, and for every $o$ in the universal cover $Z = \widetilde{M}$ the polar map $(v, r) \mapsto \pi(\phi_r v)$ on $S_{F, o}^* Z \times (0, \infty)$ is a local diffeomorphism.
\end{proposition}

\begin{proof}
The bundles $E^s \oplus \R X$ and $E^u \oplus \R X$ are continuous, invariant, and Lagrangian in $(TN, \omega)$ along $\Sigma$. On a compact regular energy level of a fiber-convex Hamiltonian, such a bundle is transverse to $V$, and there are no conjugate points~\cite[Theorem~4.8 and Corollary~A.3]{CGIP03}. Since $H$ is smooth only away from the zero section, we check the hypotheses in Appendix~\ref{app:prelim}. This proves~\eqref{eq:vert-trans}. Since both bundles have rank $n$ and $\Sigma$ is compact, $d\pi$ maps them isomorphically onto the tangent spaces of $M$, with uniformly bounded inverses.

The statement on the polar map is proved in Appendix~\ref{app:prelim}. The reason is that there are no conjugate points, and that the radial direction is transverse to the images of the vectors that are tangent to the sphere.
\end{proof}

Let $W^s, W^u, W^{ws}, W^{wu}$ be the strong and weak stable and unstable foliations of $\Sigma$. Their leaves are smooth, but transversely the foliations are in general only H\"older continuous. We call a function, a form, or a bundle \emph{uniformly smooth along} one of these foliations if it is smooth on the leaves and if its derivatives of each order along the leaves are bounded and continuous on $\Sigma$.

\begin{lemma}[Standard facts on the foliations]\label{lem:prelim}
\leavevmode
\begin{enumerate}
  \item Let $\widehat{M} \to M$ be the orientation double cover of a non-orientable $M$. Passing to $\widehat{M}$ does not change $h_{\mathrm{top}}(\phi_1)$ and $h_{m_L}(\phi_1)$. If $E^s$ and $E^u$ are smooth for $\widehat{M}$, then they are smooth for $M$. If $M$ is oriented, then $d\pi$ identifies $E_z^u$ with $\ker p \subset T_{\pi(z)} M$, where $z = (\pi(z), p)$, and this orients $E^u$ and $E^s$.
  \item The four foliations are transversely absolutely continuous, with locally bounded Jacobians in both directions. The measure $m_L$ is ergodic and has full support. Hence $\phi_t$ is topologically transitive, and there are arbitrarily large $T > 0$ such that $f = \phi_T$ is ergodic for $m_L$.
  \item The leaves have plaque charts of a uniform size whose derivatives of each order, and those of their inverses, are bounded and depend continuously on the center. On strong stable plaques, the derivatives of $f^j$ of each fixed positive order decay exponentially as $j \to \infty$. On weak stable plaques they stay bounded. The same holds for $f^{-j}$ on unstable plaques.
\end{enumerate}
\end{lemma}

These facts are standard, and we give a proof in Appendix~\ref{app:prelim}.

The next proposition produces the two volume forms that are the input for Section~\ref{sec:smooth}. Fix a smooth auxiliary Riemannian metric on $\Sigma$. Let $j_t(v) = |\det(D\phi_t|_{E_v^u})|$ be the factor by which $\phi_t$ expands volume in $E^u$, and let $J(v) = \partial_t|_{t=0}\log j_t(v)$ be its infinitesimal rate. For a closed geodesic $\gamma$ we then have $A(\gamma) = \int_\gamma J$. We write $P_{\mathrm{flow}}$ for the topological pressure of $\phi_t$.

\Needspace*{6\baselineskip}
\begin{proposition}[Transported volume forms]\label{prop:conormal}
\leavevmode
\begin{enumerate}
  \item The function $J$ is H\"older continuous, and it is uniformly smooth along $W^{wu}$. We have $P_{\mathrm{flow}}(-J) = 0$, and $m_L$ is the unique equilibrium state of $-J$. Moreover $h_{\mathrm{top}}(\phi_1) \ge h_{m_L}(\phi_1) > 0$.
  \item If $h_{m_L}(\phi_1) = h_{\mathrm{top}}(\phi_1) = h$, then there is a H\"older function $U : \Sigma \to \R$, uniformly smooth along $W^{wu}$, such that $J = h + XU$.
  \item Suppose in addition that $M$ is oriented. Then there are continuous $m$-forms $u$ and $w = \iota^* u$ on $\Sigma$ with $\iota_X u = \iota_X w = 0$ and with the following properties. The form $u$ vanishes if one of its arguments lies in $E^u$, $w$ vanishes if one of its arguments lies in $E^s$, and
  \begin{equation}\label{eq:uw}
    \phi_t^* u = e^{-ht} u, \qquad \phi_t^* w = e^{ht} w, \qquad u \wedge w = c_* (d\alpha)^m \text{ on } \ker\alpha \quad (c_* \neq 0).
  \end{equation}
  The form $u$ is uniformly smooth along $W^{wu}$, and $w$ is uniformly smooth along $W^{ws}$. In a flow box with coordinates $(p, \tau)$, where $X = \partial_\tau$ and $\alpha = d\tau + \theta(p)$, we have $u = e^{-h\tau} u(p)$ and $w = e^{h\tau} w(p)$.
\end{enumerate}
\end{proposition}

In negative curvature this is~\cite[Proposition~2.3]{Ope26}, and the general proof is similar. We give it in Appendix~\ref{app:prelim}. The idea is as follows. For~(1) and~(2), $m_L$ is the equilibrium state of $-J$ because the volume of a small Bowen ball is comparable to $1/j_t$. If $m_L$ is also the measure of maximal entropy, then the integrals of $J$ and of $h$ over each closed orbit agree, and $U$ exists by Liv\v{s}ic's theorem.

For~(3), let $M$ be oriented. The form $d\alpha$ makes $\ker\alpha / E^u$ dual to $E^u$, so the quotient carries a covolume $\nu$ with $\phi_t^*\nu = j_t^{-1}\nu$. We put $u = e^U \nu$ and $w = \iota^* u$. The relation $J = h + XU$ turns the factor $j_t^{-1}$ into $e^{-ht}$.

\section{Geodesics and points at infinity}\label{sec:endpoints}

In this section we describe the geodesics of the universal cover by their endpoints at infinity. Our goal is Theorem~\ref{thm:endpoint}, which says that any two distinct points at infinity determine a geodesic, unique up to a shift of time, and that it depends continuously on these points. For Riemannian metrics this picture goes back to Eberlein~\cite{Ebe72,Ebe73}. The last statement of Proposition~\ref{prop:vis}(3) is a form of his uniform visibility axiom, and the universal cover is Gromov hyperbolic if the geodesic flow is Anosov~\cite[Section~4.2]{KP14}.

We need this description by endpoints for reversible Finsler metrics, and we derive it from the hyperbolicity of the flow alone. In Proposition~\ref{prop:busemann} we build Busemann functions from the weak stable leaves, and we will use the inequality~\eqref{eq:cal-tri} in place of convexity in Section~\ref{sec:smooth}. In Proposition~\ref{prop:vis} we show that a geodesic far from a point is seen from that point under a small angle, which we use for Theorem~\ref{thm:endpoint} and again for volume growth in Section~\ref{sec:thermo}.

Let $Z = \widetilde{M}$ be the universal cover of $M$, with the lifted metric $F$ and its distance $d$. Let $S = S_F^* Z$ be its unit cotangent bundle, with projection $\pi : S \to Z$. The form $\alpha$, the flow $\phi_t$, and the flip $\iota$ lift to $S$. We write $\widetilde{W}^s, \widetilde{W}^u, \widetilde{W}^{ws}, \widetilde{W}^{wu}$ for the lifted foliations. Norms of derivatives on $S$ and $Z$ are taken with respect to lifted auxiliary Riemannian metrics. Distances on $Z$ are distances of $F$.

\begin{proposition}[Weak stable leaves and Busemann functions]\label{prop:busemann}
Fix a basepoint $o \in Z$ and set $S_o := S_{F, o}^* Z \cong S^{n-1}$.
\begin{enumerate}
  \item For every $z \in S$, $\pi : \widetilde{W}^{ws}(z) \to Z$ is a global $C^\infty$ diffeomorphism. In particular, the leaf of $z$ meets $S_o$ in a unique point, which we denote by $z^+$. If $\eta = z^+$, the inverse of $\pi$ on this leaf is a smooth section $N_\eta(x) = (x, p_\eta(x))$ of $S \to Z$. In lifted charts, its derivatives of each fixed order are bounded uniformly in $\eta$ and $x$.
  \item The endpoint maps $z \mapsto z^+$ and $z \mapsto z^- := (\iota z)^+$ from $S$ to $S_o$ are continuous, and $z^- \neq z^+$ for every $z$. Each of them maps every fiber $S_{F, x}^* Z$ homeomorphically onto $S_o$. The map $(x, \eta) \mapsto N_\eta(x)$ is continuous on $Z \times S_o$.
  \item For each $\eta \in S_o$, the $1$-form $p_\eta$ is closed. Since $Z$ is simply connected, there is a unique smooth function $b_\eta : Z \to \R$ with $db_\eta = -p_\eta$ and $b_\eta(o) = 0$. It is $1$-Lipschitz for $d$, and $b_\eta(\pi\phi_t(N_\eta(x))) = b_\eta(x) - t$ for all $t \in \R$. The map $(x, \eta) \mapsto b_\eta(x)$ is continuous on $Z \times S_o$.
  \item Every unit-speed geodesic segment in $Z$ is the unique global $d$-minimizer between its endpoints. In particular, polar coordinates on $S_{F, o}^* Z \times (0, \infty)$ map diffeomorphically onto $Z \setminus \{o\}$, and $Z$ is contractible.
  \item On each graph $N_\eta(Z)$, the strong stable leaves are precisely the level sets $\{N_\eta(x) : b_\eta(x) = r\}$ ($r \in \R$), which are connected. If two points of one strong stable leaf, or of one strong unstable leaf, have base points at distance at most $L$, then their distance inside the leaf is at most $C(L)$, and at most $C L$ if $L \le 1$. These constants do not depend on the leaf.
  \item Let $c_\eta(s) = \pi(\phi_s \eta)$, $s \ge 0$, be the unit-speed ray from $o$ with initial covector $\eta$. Then
  \begin{equation}\label{eq:buse-lim}
    b_\eta(x) = \lim_{s \to \infty} \bigl(d(x, c_\eta(s)) - s\bigr) \qquad \text{for all } x \in Z,
  \end{equation}
  and similarly $b_\eta(x) - b_\eta(y) = \lim_{s \to \infty}(d(x, c_{N_\eta(y)}(s)) - s)$ for all $y \in Z$. For every unit-speed geodesic line $\gamma$ in $Z$ with endpoints $\zeta = \dot{\gamma}^-$ and $\eta = \dot{\gamma}^+$, every $x, y \in \gamma$, and every $q \in Z$,
  \begin{equation}\label{eq:cal-tri}
    b_\zeta(x) + b_\eta(x) = b_\zeta(y) + b_\eta(y) \le b_\zeta(q) + b_\eta(q).
  \end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
The proofs of~(1), (2), and~(5) are routine, and we give them in Appendix~\ref{app:prelim}. For~(1), the restriction of $\pi$ to a weak stable leaf is a local diffeomorphism with uniform bounds, hence a covering of the simply connected space $Z$. Part~(2) follows from the continuity of the foliation. For~(5), the level sets of $b_\eta$ in $N_\eta(Z)$ are connected and tangent to $E^s$.

(3) Since $d\alpha$ vanishes on $E^s \oplus \R X$, the $1$-form $p_\eta = N_\eta^*\alpha$ is closed. So $b_\eta$ exists. It is the integral of $-p_\eta$ along paths from $o$, and by~(2) it depends continuously on $(x, \eta)$. Along any $C^1$ curve $\sigma : [a, b] \to Z$, duality and reversibility give $|p_\eta(\dot{\sigma})| \le F^*(\pm p_\eta) F(\dot{\sigma}) = F(\dot{\sigma})$, so
\begin{equation}\label{eq:buse-lip}
  \bigl|b_\eta(\sigma(b)) - b_\eta(\sigma(a))\bigr| = \left|\int_a^b p_\eta(\dot{\sigma}(t))\,dt\right| \le L_F(\sigma).
\end{equation}
Thus $b_\eta$ is $1$-Lipschitz. Along an orbit $\sigma(t) = \pi\phi_t(N_\eta(x))$ inside $N_\eta(Z)$, the tangent vector $\dot{\sigma}(t)$ is Legendre-dual to $p_\eta(\sigma(t))$. Therefore $p_\eta(\dot{\sigma}(t)) = \alpha(X) = 1$, which yields $b_\eta(\sigma(t)) = b_\eta(x) - t$.

(4) Take any unit-speed geodesic segment $\sigma : [0, T] \to Z$ with initial covector $z$ and future endpoint $\eta = z^+$. For any competing $C^1$ curve $\tilde{\sigma}$ with the same endpoints,~\eqref{eq:buse-lip} yields $L_F(\tilde{\sigma}) \ge b_\eta(\sigma(0)) - b_\eta(\sigma(T)) = T = L_F(\sigma)$. If equality holds, then $p_\eta(\dot{\tilde{\sigma}}) = F(\dot{\tilde{\sigma}})$ everywhere. Since $F$ is strictly convex, $\dot{\tilde{\sigma}}$ is then a nonnegative multiple of the vector $d\pi(X \circ N_\eta(\tilde{\sigma}))$ at every point, so $\tilde{\sigma}$ is a reparametrization of $\sigma$. Because $(Z, d)$ is complete, any two points are joined by a minimizer. Combined with Proposition~\ref{prop:trans}, $(v, r) \mapsto \pi\phi_r v$ is a bijective local diffeomorphism from $S_o \times (0, \infty)$ onto $Z \setminus \{o\}$, so $Z$ contracts onto $o$ along geodesic rays.

(6) Fix $x \in Z$ and $s \ge 0$. Since $b_\eta$ is $1$-Lipschitz, $d(x, c_\eta(s)) \ge b_\eta(x) - b_\eta(c_\eta(s)) = b_\eta(x) + s$. For the upper bound, $N_\eta(x)$ and $\phi_{-b_\eta(x)}(\eta)$ lie in $\{b_\eta = b_\eta(x)\}$, so strong stable contraction yields $d(\pi\phi_{s + b_\eta(x)}(N_\eta(x)), c_\eta(s)) \to 0$ as $s \to \infty$. The triangle inequality then gives $d(x, c_\eta(s)) \le s + b_\eta(x) + o(1)$, which proves~\eqref{eq:buse-lim}. If we take $y$ as the base point instead of $o$, then $b_\eta$ changes by the constant $b_\eta(y)$, and we obtain the second formula. Next let $\gamma(t)$ be a unit-speed line with endpoints $(\zeta, \eta)$ and $y = \gamma(0)$. Then $b_\eta(\gamma(t)) = b_\eta(y) - t$ and $b_\zeta(\gamma(t)) = b_\zeta(y) + t$, so $b_\zeta + b_\eta$ is constant along $\gamma$. For any $q \in Z$ and $s > 0$, global minimality of $\gamma|_{[-s, s]}$ and the triangle inequality yield
\[
  \bigl(d(q, \gamma(s)) - s\bigr) + \bigl(d(q, \gamma(-s)) - s\bigr) \ge d(\gamma(-s), \gamma(s)) - 2s = 0.
\]
We let $s \to \infty$ and apply the second formula in~(6) to the two rays of $\gamma$ that start at $y$. The result is $(b_\eta(q) - b_\eta(y)) + (b_\zeta(q) - b_\zeta(y)) \ge 0$, which is~\eqref{eq:cal-tri}.
\end{proof}

\begin{proposition}[Expansion in polar coordinates and visibility]\label{prop:vis}
Let $\Theta_o : Z \setminus \{o\} \to S_o$ send $x$ to the initial unit covector in $S_o$ of the unique minimizing segment from $o$ to $x$. Measure $\|D\Theta_o(x)\|$ from the Finsler norm $F_x$ on $T_x Z$ to the auxiliary Riemannian metric on $S_o$. There exist constants $C, a, R_0 > 0$ depending only on $(M, F)$ (and the auxiliary metric on $S_o$) such that:
\begin{enumerate}
  \item For every $x \in Z$ with $r = d(o, x) \ge R_0$,
  \begin{equation}\label{eq:polar-exp}
    \|D\Theta_o(x)\| \le C e^{-a r}.
  \end{equation}
  \item Along every unit-speed geodesic ray $c(t) = \pi(\phi_t v)$ ($t \ge 0$), $\lim_{t \to \infty}\Theta_o(c(t)) = v^+$ (and $\lim_{t \to -\infty}\Theta_o(c(t)) = v^-$ on full lines).
  \item For every $R \ge R_0$ and every geodesic segment or full line $\gamma$ staying outside $B_F(o, R)$, the angular variation of $\Theta_o \circ \gamma$ in $S_o$ satisfies
  \begin{equation}\label{eq:vis-sum}
    \Length_{S_o}(\Theta_o \circ \gamma) \le 2C \sum_{j=0}^{\infty} (R + j + 1) e^{-a(R + j)} \xrightarrow{R \to \infty} 0.
  \end{equation}
  In particular, for every $\delta > 0$ there exists $R(\delta) < \infty$ such that every geodesic line $\gamma$ with $d_{S_o}(\dot{\gamma}^-, \dot{\gamma}^+) \ge \delta$ meets the compact ball $\overline{B_F(o, R(\delta))}$.
\end{enumerate}
\end{proposition}

We prove Proposition~\ref{prop:vis} in Appendix~\ref{app:prelim}, and here is the idea. For~(1), we take a vector at $o$ that is tangent to the cotangent sphere. By Proposition~\ref{prop:trans} its $E^u$-component is not small, so the flow expands it exponentially, and the inverse map $D\Theta_o$ contracts at the same rate. For~(3), a geodesic is minimizing, so it spends at most the time $2(R + j + 1)$ at distances between $R + j$ and $R + j + 1$ from $o$, and we integrate~(1) over these pieces. Part~(2) follows from~(1), since two rays with the same endpoint approach each other.

\begin{theorem}[Geodesics and their endpoints]\label{thm:endpoint}
The endpoint map
\begin{equation}\label{eq:endpoint}
  \mathcal{E} : S \longrightarrow \bigl((S_o \times S_o) \setminus \Delta\bigr) \times \R, \qquad \mathcal{E}(v) := \bigl(v^-, v^+, b_{v^+}(\pi v)\bigr),
\end{equation}
is a homeomorphism. In particular, for every ordered pair $(\zeta, \eta)$ of distinct points of $S_o$ there is a unit-speed geodesic line from $\zeta$ to $\eta$. It is unique up to a shift of time. If the value of $b_\eta$ at time zero is fixed, it depends continuously on $(\zeta, \eta)$.
\end{theorem}

\begin{proof}
Fix $\eta \in S_o$ and $r \in \R$, and let $A = \{N_\eta(x) : b_\eta(x) = r\}$ be the strong stable leaf. By Proposition~\ref{prop:busemann}(2) and~(5), $A$ is connected, embedded as a closed smooth submanifold of $S$, and $e_- : A \to S_o \setminus \{\eta\}$, $v \mapsto v^-$, is continuous. The leaf $A$ is tangent to $E^s$, so it is transverse to $\widetilde{W}^{wu}$. The sphere $S_o$ is tangent to $V$, so it is transverse to $\widetilde{W}^{wu}$ by Proposition~\ref{prop:trans}. Both have dimension $m$. Each weak unstable leaf meets $S_o$ in exactly one point. Near each point of $A$, the map $e_-$ is therefore the holonomy of $\widetilde{W}^{wu}$ from $A$ to $S_o$, followed by $\iota$. Hence $e_-$ is a local homeomorphism.

To check properness of $e_-$, let $K \subset S_o \setminus \{\eta\}$ be compact, so $\delta := \inf_{\zeta \in K} d_{S_o}(\zeta, \eta) > 0$. For each $v \in e_-^{-1}(K)$, Proposition~\ref{prop:vis}(3) gives $t_v \in \R$ with $y_v := \pi(\phi_{t_v} v) \in \overline{B_F(o, R(\delta))}$. Since $b_\eta$ is $1$-Lipschitz and $b_\eta(o) = 0$, $|b_\eta(y_v)| \le R(\delta)$. Because $b_\eta(\pi\phi_{t_v} v) = r - t_v$, we get $|t_v| \le |r| + R(\delta)$, so $v = \phi_{-t_v}(\phi_{t_v} v)$ stays inside the compact set $\phi_{[-|r|-R(\delta),\, |r|+R(\delta)]}(\pi^{-1}(\overline{B_F(o, R(\delta))})) \cap A$.

Thus $e_- : A \to S_o \setminus \{\eta\}$ is a proper local homeomorphism between nonempty connected manifolds, and hence a covering map. Since $S_o \setminus \{\eta\} \cong \R^{n-1}$ is simply connected, $e_-$ is a homeomorphism. Hence $\mathcal{E}$ is a continuous bijection; the same compactness bound shows $\mathcal{E}^{-1}(K \times [r_1, r_2])$ is compact for any compact $K \subset (S_o \times S_o) \setminus \Delta$ and $[r_1, r_2] \subset \R$, so $\mathcal{E}$ is proper and therefore a homeomorphism.
\end{proof}

\section{Smoothness of the Anosov splitting}\label{sec:smooth}

The goal of this section is the following theorem.

\begin{theorem}[Smooth splitting]\label{thm:smooth}
Let $(M, F)$ be as in Theorem~\textup{\ref{thm:finsler-rigidity}}. If $h_{m_L}(\phi_1) = h_{\mathrm{top}}(\phi_1)$, then $E^s$ and $E^u$ are $C^\infty$ subbundles of $T\Sigma$.
\end{theorem}

In negative curvature this is proved in~\cite[Sections~3--8]{Ope26}. The curvature enters that proof in two essential ways. Convexity of Busemann functions excludes one of two alternatives. Jacobi fields and bounds for the Hessians of Busemann functions control the coordinates in which the other alternative leads to smooth bundles. We replace the first by the results of Section~\ref{sec:endpoints}, and the second by coordinates on the cotangent spheres. Appendix~\ref{app:trace} lists all uses of curvature in~\cite{Ope26} and what replaces them.

\subsection*{The two alternatives}
In short, the relations~\eqref{eq:uw} leave two possibilities. Either the Taylor coefficients of the leaves fit together, and then we obtain smooth functions that label the leaves, or there is a one-parameter family of geodesics that would have to converge and to diverge at the same time. The results of Section~\ref{sec:endpoints} exclude the second case. We first explain how these alternatives arise.

The forms $u$ and $w$ of Proposition~\ref{prop:conormal} are smooth along the leaves of one foliation each, but we know only that they are continuous on $\Sigma$. So we cannot yet use Taylor series of $u$ and $w$ in all directions. In~\cite[Sections~3 and~4]{Ope26} one fixes a leaf and records, at the points of this leaf, the Taylor coefficients of the leaves of the other foliation and of the form along them. These coefficients satisfy polynomial relations, and one considers all solutions of these relations. The solutions span two families of formal $m$-covectors, one containing $u$ and the other containing $w$. Unlike $u$ and $w$ themselves, these families have Taylor coefficients in all directions. Sections~5 and~6 of~\cite{Ope26} study the Lie algebra of the formal vector fields that preserve $\alpha$ and both families. If this algebra has finite dimension, then there are formal subbundles, invariant under the algebra, whose values at the point are $E^s$ and $E^u$. If it has infinite dimension, then there are nonzero subspaces of $E^s$ and of $E^u$ inside a common formal bundle with a flat connection. In this second case we could move a whole curve of geodesics in an unstable direction by parallel transport. This is what we have to exclude.

To state this precisely we use the following terms. A \emph{formal subbundle} of $T\Sigma$ assigns to a point $v$ all Taylor coefficients at $v$ of a subbundle. No convergence is assumed, and the constant term is called the \emph{center value} at $v$. A property holds at \emph{typical} points if it holds on an invariant set of full measure, and a leaf is typical if almost all its points are.

\begin{proposition}[Two alternatives, {\cite{Ope26}}]\label{prop:input}
Suppose that $M$ is oriented and that $h_{m_L}(\phi_1) = h_{\mathrm{top}}(\phi_1)$. Then one of the following two alternatives holds.
\begin{enumerate}[label=(\alph*)]
  \item At typical points there are formal subbundles of $\ker\alpha$ with center values $E^s$ and $E^u$.
  \item At typical points there is a formal integrable isotropic subbundle $P$ of $\ker\alpha$ with a canonical flat torsion-free connection along its formal leaves. It contains two formal subbundles $P^s$ and $P^u$ that are parallel for this connection. Their center values are nonzero subspaces of $E^s$ and $E^u$ of equal dimension.
\end{enumerate}
In both cases these objects are regular along the leaves in the sense of Proposition~\textup{\ref{prop:supplement}} in Appendix~\textup{\ref{app:trace}}.
\end{proposition}

\begin{proof}
This is~\cite[Proposition~6.11, Theorem~6.12, and Lemmas~7.1--7.2]{Ope26}, with the bounds of~\cite[Lemma~4.14]{Ope26}. The proof there uses the forms $u$ and $w$ with~\eqref{eq:uw} and $w = \iota^* u$, the smooth bounds along the leaves, the absolute continuity of the foliations, and the ergodicity of $m_L$. Proposition~\ref{prop:conormal} and Lemma~\ref{lem:prelim} supply all of these without a curvature assumption. In Appendix~\ref{app:trace} we go through Sections~3--6 of~\cite{Ope26} and check this claim.
\end{proof}

\subsection*{The second alternative is impossible}
We now work on the universal cover, in the notation of Section~\ref{sec:endpoints}. The next lemma says what alternative~(b) means for geodesics. There are two moving points $a(t)$ and $z(t)$ in $S$. Each of them stays in its own strong stable leaf, so its future endpoint is fixed, and so is the value of the Busemann function for this endpoint. At every time $t$ the two points lie in one strong unstable leaf, so they have the same past endpoint and the same value of the Busemann function for it. At the same time $a(t)$ leaves every compact set. We will see that this is impossible.

\begin{lemma}[{\cite[Sections~7.1--7.5]{Ope26}}]\label{lem:rectangle}
Suppose that alternative~\textup{(b)} holds. Then there are smooth curves $a, z : [0, \infty) \to S$ with the following properties. The curve $a$ lies in one strong stable leaf $\widetilde{W}^s(v)$, where $v = a(0)$, and eventually stays outside every compact subset of this leaf. The curve $z$ satisfies
\begin{equation}\label{eq:zcurve}
  z(0) \neq v \qquad \text{and} \qquad z(t) \in \widetilde{W}^u(a(t)) \cap \widetilde{W}^s(z(0)) \quad \text{for all } t \ge 0.
\end{equation}
\end{lemma}

\begin{proof}
Let $v$ be a typical point whose strong stable leaf $\widetilde{W}^s(v)$ is typical. By~\cite[Proposition~7.5]{Ope26} there is a curve $a(t)$, $t \ge 0$, in this leaf that starts at $a(0) = v$ with a nonzero velocity in $P^s_v$, stays tangent to $P^s$, and is a straight ray for the connection in~(b). It eventually leaves every compact subset of the leaf. By~\cite[Propositions~7.12 and~7.14]{Ope26} there are maps $\mathcal{R}_a : P_a^u \to \widetilde{W}^u(a)$, smooth also in the point $a$ of the leaf, with $\mathcal{R}_a(0) = a$ and with the inclusion as derivative at $0$. If $V(t)$ is parallel along a curve $a(t)$ tangent to $P^s$, then $\mathcal{R}_{a(t)}(V(t))$ stays in one strong stable leaf. We take a small nonzero vector $V(0) \in P_v^u$, let $V(t)$ be its parallel transport along the ray, and put $z(t) = \mathcal{R}_{a(t)}(V(t))$. Since the derivative of $\mathcal{R}_v$ at $0$ is the inclusion, $z(0) \neq v$ if $V(0)$ is small. In Appendix~\ref{app:trace} we check that these constructions do not use curvature.
\end{proof}

\begin{proposition}\label{prop:no-b}
Alternative~\textup{(b)} of Proposition~\textup{\ref{prop:input}} does not occur.
\end{proposition}

\begin{proof}
The idea is that the geodesic of $z(t)$ would have to converge and to diverge at the same time (Figure~\ref{fig:endpoint}). We follow~\cite[Proposition~7.15]{Ope26}, where the main inequality comes from the convexity of Busemann functions. Here it is~\eqref{eq:cal-tri}, which comes from the triangle inequality.

Suppose that~(b) holds, and let $a$ and $z$ be as in Lemma~\ref{lem:rectangle}. Put $\eta = v^+$, $\eta' = z(0)^+$, and $\zeta_t = a(t)^-$. The points $z(0)$ and $v$ are distinct and lie in one strong unstable leaf. By Proposition~\ref{prop:busemann}(5) and the flip, they have the same past endpoint $\zeta_0$ and the same value of $b_{\zeta_0}$, so $\eta' \neq \eta$ by Theorem~\ref{thm:endpoint}. By the same two results, the past endpoint defines a homeomorphism from $\widetilde{W}^s(v)$ onto $S_o \setminus \{\eta\}$. Since $a(t)$ eventually leaves every compact subset of $\widetilde{W}^s(v)$, it follows that $\zeta_t \to \eta$ as $t \to \infty$.

\emph{The geodesic of $a(t)$ diverges.} Let $R > 0$. By~\eqref{eq:cal-tri}, applied to the geodesic of $a(t)$ and the point $c_\eta(R)$,
\[
  b_\eta(\pi a(t)) + b_{\zeta_t}(\pi a(t)) \le b_\eta(c_\eta(R)) + b_{\zeta_t}(c_\eta(R)).
\]
As $t \to \infty$, the right-hand side tends to $2 b_\eta(c_\eta(R)) = -2R$, because $b_\zeta$ depends continuously on $\zeta$ (Proposition~\ref{prop:busemann}(3)). The first term on the left does not depend on $t$. Since $R$ is arbitrary,
\begin{equation}\label{eq:b-inf}
  \lim_{t \to \infty} b_{\zeta_t}(\pi a(t)) = -\infty.
\end{equation}

\emph{The geodesic of $z(t)$ converges.} By~\eqref{eq:zcurve}, $z(t)$ has the endpoints $z(t)^- = \zeta_t$ and $z(t)^+ = \eta'$, and $b_{\eta'}(\pi z(t)) = b_{\eta'}(\pi z(0))$. Since $(\zeta_t, \eta')$ tends to $(\eta, \eta')$ and $\eta \neq \eta'$, Theorem~\ref{thm:endpoint} shows that $z(t)$ converges in $S$. In particular $b_{\zeta_t}(\pi z(t))$ stays bounded. But $z(t)$ and $a(t)$ lie in one strong unstable leaf, so $b_{\zeta_t}(\pi z(t)) = b_{\zeta_t}(\pi a(t))$. This contradicts~\eqref{eq:b-inf}.
\end{proof}

\begin{figure}[t]
  \centering
  \includegraphics[width=0.80\textwidth]{figs/fig2_moving_endpoint.pdf}
  \caption{The proof of Proposition~\ref{prop:no-b}, drawn in the hyperbolic disk. As $t \to \infty$, the endpoint $\zeta_t$ tends to $\eta$. \textbf{(a)}~The geodesic through $a(t)$, from $\zeta_t$ to $\eta$, leaves every compact set. \textbf{(b)}~The geodesic through $z(t)$, from $\zeta_t$ to $\eta'$, converges to the one from $\eta$ to $\eta'$ (dashed). The Busemann function $b_{\zeta_t}$ has the same value at $a(t)$ and at $z(t)$, but it tends to $-\infty$ along~(a) and stays bounded along~(b).}
  \label{fig:endpoint}
\end{figure}

\subsection*{The first alternative gives smooth bundles}
Suppose now that alternative~(a) holds. Let $A_{\mathrm{all}}$ be a typical strong stable leaf in $S$, and let $\eta$ be its future endpoint. Let $A \subset A_{\mathrm{all}}$ be a small open set with smooth coordinates $q_A : A \to \R^m$. By Theorem~\ref{thm:endpoint}, the set $U = \{v \in S : v^- \in e_-(A)\}$ is open, and for $v \in U$ there is a unique point $a(v) \in A$ with $a(v)^- = v^-$. We put $q(v) = q_A(a(v))$. This function $q : U \to \R^m$ is continuous, and it is constant on weak unstable leaves. In other words, $q$ labels the weak unstable leaves that meet $A$ by their points of intersection with $A$.

\begin{proposition}\label{prop:q-smooth}
Suppose that alternative~\textup{(a)} holds. Then $q$ is of class $C^\infty$ on $U$.
\end{proposition}

The proof is in Appendix~\ref{app:trace}. It follows~\cite[Sections~8.1--8.3]{Ope26}, and here is the idea. Let $B$ be the union of the flow lines through $A$. Alternative~(a) provides all formal derivatives of $q$ at the points of $B$. Let $f = \phi_T$ be an ergodic time map as in Lemma~\ref{lem:prelim}(2). Under $f^{-k}$, a point $v \in U$ approaches the weak stable leaf that contains $B$ exponentially fast. We replace $q$ by its Taylor polynomial at a nearby point of that leaf and transport it back by $f^k$. If the degree of the polynomial is large, then the error decays faster than the derivatives of $f^{-k}$ of order at most $j$ grow. So for each $j$ the polynomials of large enough degree converge in $C^j$. To form these Taylor polynomials we need smooth coordinates that vanish on the weak stable leaf. In~\cite{Ope26} they are components of the unit vector, and Jacobi fields control them. We use the difference of two covectors instead.

\begin{proof}[Proof of Theorem~\ref{thm:smooth}]
By Lemma~\ref{lem:prelim}(1) we may assume that $M$ is oriented. By Propositions~\ref{prop:input} and~\ref{prop:no-b}, alternative~(a) holds, and by Proposition~\ref{prop:q-smooth} the function $q$ is smooth on $U$. The rest of the proof follows~\cite[Section~8.4]{Ope26}.

We show that $dq$ is surjective on $U$. Let $x \in Z$. The sphere $S_{F, x}^* Z$ and the leaf $A$ are smooth transversals of dimension $m$ to the weak unstable foliation (Proposition~\ref{prop:trans}). Near each point of $U \cap S_{F, x}^* Z$, the restriction of $q$ to this sphere is the holonomy of the foliation from the sphere to $A$, followed by $q_A$. By Lemma~\ref{lem:prelim}(2), this holonomy changes volumes at most by a bounded factor, in both directions. So locally there is a constant $c > 0$ with $\Vol(q(E)) \ge c \Vol(E)$ for all measurable sets $E$ in the sphere. If the differential of the restriction were singular at a point, then the image of a ball of radius $r$ around this point would have volume $o(r^m)$, a contradiction. Hence $dq$ is surjective.

The kernel of $dq$ is therefore a smooth bundle of rank $m + 1$. It contains $E^u \oplus \R X$, because $q$ is constant on weak unstable leaves, and the ranks agree. So $E^u = \ker dq \cap \ker\alpha$ is smooth on $U$. The sets $U$ for different $A \subset A_{\mathrm{all}}$ cover all points $v \in S$ with $v^- \neq \eta$. A single weak stable leaf has measure zero, so there is a second typical strong stable leaf with a future endpoint different from $\eta$. It covers the points with $v^- = \eta$. Thus $E^u$ is smooth on $S$. By the flip, $E^s = \iota_* E^u$ is smooth as well, and both bundles descend to $\Sigma$.
\end{proof}

\section{The flow: proof of Theorem~\ref{thm:finsler-rigidity}}\label{sec:classify}

\begin{proof}[Proof of Theorem~\ref{thm:finsler-rigidity}]
Suppose first that $h_{m_L}(\phi_1) = h_{\mathrm{top}}(\phi_1)$. By Theorem~\ref{thm:smooth}, $E^s$ and $E^u$ are $C^\infty$ subbundles of $T\Sigma$. We apply the classification theorem of Benoist, Foulon, and Labourie~\cite[Theorem~1bis, Section~7.2; proved in Section~7.4]{BFL92} to the contact form $\alpha$ on the closed connected manifold $\Sigma$. We cannot use~\cite[Theorem~2]{BFL92}, on geodesic flows, because it assumes negative curvature. In the notation of~\cite[Section~7.1]{BFL92}, we obtain a triple $(Y, \Gamma_0, c)$ with the following properties.
\begin{enumerate}
  \item $Y$ is a simply connected rank-one symmetric space of strictly negative curvature, scaled as in~\cite[Section~7.4.1]{BFL92} so that the generator of the model flow has unit speed. Since $n \ge 3$, $S^* Y$ is simply connected.
  \item $\Gamma_0 \subset \Isom(Y)$ is discrete and cocompact, and $c \in \Hom(\Gamma_0, \R)$ lies in the open set $\Omega$ of~\cite[Section~7.1.1]{BFL92}. The group $\Gamma := \{(\gamma_0, c(\gamma_0)) : \gamma_0 \in \Gamma_0\} \subset \Isom(Y) \times \R$ acts freely and cocompactly on $S^* Y$ by $(\gamma_0, c(\gamma_0)) \cdot w = \phi_{c(\gamma_0)}^Y((D\gamma_0^{-1})^* w)$.
  \item There is a $C^\infty$ diffeomorphism $\Psi : \Sigma \to V_1 := \Gamma \backslash S^* Y$ with $\Psi \circ \phi_t^F = \phi_t^1 \circ \Psi$ for all $t \in \R$.
\end{enumerate}

We first show that $\Gamma_0$ has no torsion. Since $n \ge 3$, the fiber $S^{n-1}$ of $\Sigma \to M$ is simply connected, and hence $\pi_1(M) \cong \pi_1(\Sigma) \cong \Gamma \cong \Gamma_0$, where $\Psi$ induces the second isomorphism. The universal cover $Z$ of $M$ is contractible by Proposition~\ref{prop:busemann}(4), and the fundamental group of a closed manifold with contractible universal cover has no torsion. Point stabilizers in the discrete group $\Gamma_0$ are finite, and hence trivial. Thus $\Gamma_0$ acts freely on $Y$, and $M_0 := \Gamma_0 \backslash Y$ is a closed connected negatively curved rank-one locally symmetric Riemannian manifold.

We now prove that $c \equiv 0$. Let $\gamma_0 \in \Gamma_0$ be nontrivial. Since $M_0$ is closed and negatively curved, $\gamma_0$ translates an axis in $Y$ by a length $\ell = \ell_Y(\gamma_0) > 0$. Let $w \in S^* Y$ be the unit covector on this axis that points in the direction of the translation, so that $\gamma_0$ maps $w$ to $\phi_\ell^Y w$. Then
\[
  (\gamma_0, c(\gamma_0)) \cdot w = \phi_{\ell + c(\gamma_0)}^Y w,
\]
and the point of $V_1$ represented by $w$ returns to itself after the signed time $\ell + c(\gamma_0)$. We compute the logarithm of the determinant of the return map on $E^u$ in two ways. The return map is the derivative at $w$ of $(\gamma_0, c(\gamma_0))^{-1} \circ \phi_{\ell + c(\gamma_0)}^Y$. The element $(\gamma_0, c(\gamma_0))$ is $\gamma_0$ followed by the flow for time $c(\gamma_0)$. So this time cancels, and the return map is the derivative of $\gamma_0^{-1} \circ \phi_\ell^Y$. The flow of $Y$ multiplies the $\Isom(Y)$-invariant volume on $E^u$ by $e^{h_0 t}$, where $h_0 > 0$ is the volume entropy of $Y$, so the logarithm is $h_0 \ell$. On the other hand, $J = h + XU$ by Proposition~\ref{prop:conormal}(2), and $\Psi$ is a smooth conjugacy, so the logarithm is $h$ times the return time. The same computation applies to $\gamma_0^{-1}$, which has the same translation length and satisfies $c(\gamma_0^{-1}) = -c(\gamma_0)$. Therefore
\begin{equation}\label{eq:c-zero}
  h\bigl(\ell + c(\gamma_0)\bigr) = h_0 \ell = h\bigl(\ell - c(\gamma_0)\bigr), \qquad \text{hence } c(\gamma_0) = 0,
\end{equation}
because $h > 0$.
Thus $V_1 = S_{g_0}^* M_0$, and $\Psi : S_F^* M \to S_{g_0}^* M_0$ is a $C^\infty$ conjugacy between $\phi_t^F$ and $\phi_t^{g_0}$.

It follows that $\Psi_* X_F = X_{g_0}$ and that $\Psi$ maps $E_F^s$ and $E_F^u$ onto $E_{g_0}^s$ and $E_{g_0}^u$. The contact form of a contact Anosov flow is determined by $\alpha(X) = 1$ and $\ker\alpha = E^s \oplus E^u$, so $\Psi^*\alpha_{g_0} = \alpha_F$, and $\Psi$ preserves the total contact volume. By Stokes's theorem on the unit codisc bundle $B_F^* M = \{F^* \le 1\}$,
\begin{equation}\label{eq:ht-stokes}
  \int_{S_F^* M} \alpha_F \wedge (d\alpha_F)^{n-1} = \int_{B_F^* M} (d\lambda)^n = n!\,\omega_n \Vol_{\mathrm{HT}}(M, F),
\end{equation}
where $\lambda = p\,dx$. The same identity holds on $(M_0, g_0)$, where the Holmes--Thompson volume is the Riemannian volume. Hence $\Vol_{\mathrm{HT}}(M, F) = \Vol(M_0, g_0)$. Finally, $\Psi$ maps each periodic orbit of $\phi_t^F$ to a periodic orbit of $\phi_t^{g_0}$ with the same period, and it respects the isomorphism $\Psi_* : \pi_1(M) \to \pi_1(M_0)$. So the marked length spectra coincide.

Conversely, suppose that $\Psi : S_F^* M \to S_{g_0}^* M_0$ is a strict contact conjugacy, where $(M_0, g_0)$ is a closed negatively curved rank-one locally symmetric Riemannian manifold. Then $\Psi$ preserves the topological entropy and $m_L$, so it is enough to prove~\eqref{eq:ent-eq} for $(M_0, g_0)$. Let $Y$ be its universal cover. The group $\Isom(Y)$ acts transitively on $S^* Y$, because $Y$ has rank one, and its point stabilizers there are compact. Hence $S^* Y$ carries an $\Isom(Y)$-invariant Riemannian metric, which descends to $S_{g_0}^* M_0$. For this auxiliary metric the function $J$ is invariant under a transitive group, so it is a constant $h_0$. By Proposition~\ref{prop:conormal}(1) we have $0 = P_{\mathrm{flow}}(-J) = h_{\mathrm{top}}(\phi_1^{g_0}) - h_0$ and $h_{m_L}(\phi_1^{g_0}) = \int J\,dm_L = h_0$.
\end{proof}

\begin{remark}[Reversibility]\label{rem:c-irrev}
The proof that $c \equiv 0$ does not use the flip $\iota$. For reversible $F$ one can also argue without entropy, as in~\cite[Lemma~7.5.2]{BFL92} and~\cite[Section~9]{Ope26}. Since $c \in \Omega$, we have $|c(\gamma_0)| < \ell$, so a closed orbit in the class of $\gamma_0$ has period $\ell + c(\gamma_0)$. The flip sends it to a closed orbit of the same period in the inverse class, so $\ell + c(\gamma_0) = \ell - c(\gamma_0)$, and hence $c(\gamma_0) = 0$.
\end{remark}

\section{Non-Riemannian examples: proof of Theorem~\ref{thm:nonisom}}\label{sec:nonisom}

\begin{figure}[t]
  \centering
  \includegraphics[width=0.86\textwidth]{figs/fig3_cospheres.pdf}
  \caption{The metrics $F_s$ obtained from $g_1(p) = p_1^3 / |p|^2$, computed from~\eqref{eq:fiber-ode}. \textbf{(a)}~Unit cospheres of $F_s$ at $x = 0$ in the $(p_1, p_2)$-plane. For $s \neq 0$ they are strictly convex and symmetric, but not ellipses. \textbf{(b)}~The amount by which the product $|K_s|\,|K_s^\circ|$ of the areas of the unit ball and its polar body in this plane falls short of its maximum $\pi^2$. This illustrates the inequality $\Vol_{\mathrm{HT}} < \Vol_{\mathrm{BH}}$.}
  \label{fig:finsler}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{thm:nonisom}]
We deform $g_0$ by symplectic maps that commute with the dilations of the fibers.

\emph{Homogeneous symplectic maps.} Let $(M_0, g_0)$ be a closed connected negatively curved rank-one locally symmetric Riemannian manifold of dimension $n \ge 3$. Let $G : T^* M_0 \setminus 0 \to \R$ be a smooth function that is odd in $p$ and positively $1$-homogeneous in $p$. Its Hamiltonian vector field $X_G$, given by $\dot{x} = G_p$ and $\dot{p} = -G_x$, is invariant under the dilations $\delta_r(x, p) = (x, r p)$, $r > 0$, because $X_G(x, r p) = (G_p(x, p), -r G_x(x, p)) = D\delta_r(X_G(x, p))$. Since $S_{g_0}^* M_0$ is compact, $X_G$ is therefore complete, and its flow $\Phi_s$ commutes with all $\delta_r$. We have $\iota^* d\lambda = -d\lambda$ and $\iota^* G = -G$, so $\iota_* X_G = X_G$, and $\Phi_s$ also commutes with the flip $\iota(x, p) = (x, -p)$. By Euler's identity, $\lambda(X_G) = p \cdot G_p = G$, and by Cartan's formula
\begin{equation}\label{eq:exact-symp}
  \mathcal{L}_{X_G}\lambda = d\bigl(\lambda(X_G)\bigr) + \iota_{X_G} d\lambda = dG - dG = 0, \qquad \text{hence } \Phi_s^*\lambda = \lambda \quad \text{for all } s \in \R.
\end{equation}

\emph{The metrics $F_s$.} Put $H_0(x, p) = \tfrac{1}{2}|p|_{g_0^*}^2$, $F_s^*(x, p) := |\Phi_{-s}(x, p)|_{g_0^*}$, and $H_s := \tfrac{1}{2}(F_s^*)^2 = H_0 \circ \Phi_{-s}$. The function $F_s^*$ is smooth, positive, positively $1$-homogeneous, and even. The fiber Hessian of $H_0$ is positive definite, and by compactness of $S_{g_0}^* M_0$ and by homogeneity the same is true for $H_s$ if $|s|$ is small. For such $s$, $F_s^*$ is the dual of a smooth strongly convex reversible Finsler metric $F_s$ on $M_0$. We write $L_s = \tfrac{1}{2} F_s^2$. By definition $\Phi_s$ maps $S_{g_0}^* M_0$ onto $S_{F_s}^* M_0$, and by~\eqref{eq:exact-symp} it pulls $\alpha_{F_s}$ back to $\alpha_{g_0}$. So $\Phi_s$ is a strict contact conjugacy between the two geodesic flows (compare~\cite[Appendix~D, Proposition~D.1]{AASS23}). Hence $F_s$ is Anosov, satisfies $h_{m_L}(F_s) = h_{\mathrm{top}}(F_s)$, and has the same Holmes--Thompson volume as $g_0$. Since $\Phi_s$ is joined to the identity by the conjugacies $\Phi_{ts}$, $0 \le t \le 1$, it preserves free homotopy classes, so the marked length spectra agree as well.

\emph{The metric at one point.} Choose Riemannian normal coordinates $x = (x_1, \dots, x_n)$ centered at a point $x_0 \in M_0$, so that $g_0^{ij}(0) = \delta^{ij}$. Let $\chi$ be a smooth cutoff function supported in the chart, with $\chi = 1$ near $x = 0$. For a smooth odd $1$-homogeneous function $g_1$ on $\R^n \setminus 0$ put $G(x, p) := \chi(x) x_1 g_1(p)$, extended by zero. On the cotangent fiber at $x = 0$ we have $\dot{x} = G_p(0, p) = 0$. So $\Phi_s$ preserves this fiber, and $\Phi_{-s}(0, p)$ solves
\begin{equation}\label{eq:fiber-ode}
  \dot{p}_1 = g_1(p), \qquad \dot{p}_i = 0 \quad (i = 2, \dots, n).
\end{equation}
Since $H_s(0, p) = \tfrac{1}{2}|\Phi_{-s}(0, p)|^2$, we obtain the first of the two formulas
\begin{equation}\label{eq:first-var}
  \left.\partial_s H_s(0, p)\right|_{s=0} = p_1 g_1(p), \qquad \left.\partial_s L_s(0, v)\right|_{s=0} = -v_1 g_1(v).
\end{equation}
The second follows from the first, because $L_s(0, v)$ is the critical value of $p \cdot v - H_s(0, p)$, and at $s = 0$ the critical point is $p = v$.

\emph{An explicit example.} Let $g_1(p) = p_1^3 / |p|^2$ (Figure~\ref{fig:finsler}). Then $(F_s^*)^2(0, p) = |p|^2 + 2s p_1^4 / |p|^2 + O(s^2)$. To see that this is not a quadratic form, define for functions $u$ on $S^{n-1}$
\[
  \Lambda(u) := u(e_1) + u(e_2) - u\bigl((e_1 + e_2)/\sqrt{2}\bigr) - u\bigl((e_1 - e_2)/\sqrt{2}\bigr).
\]
By the parallelogram law, $\Lambda(Q) = 0$ for every quadratic form $Q$, whereas $\Lambda(2 p_1^4 / |p|^2) = 2 + 0 - \tfrac{1}{2} - \tfrac{1}{2} = 1$. Thus $\Lambda((F_s^*)^2(0, \cdot)) = s + O(s^2)$, and $F_s$ is not Riemannian at $x = 0$ for small $s \neq 0$. We can also compute a component of the Cartan tensor $C_s = \tfrac{1}{2} D_v^3 L_s$. By~\eqref{eq:first-var} and $t^4 / (t^2 + 4) = t^2 - 4 + 16 / (t^2 + 4)$,
\begin{equation}\label{eq:cartan-explicit}
  (C_s)_{111}\bigl(0, (1, 2, 0, \dots, 0)\bigr) = -\frac{s}{2}\left.\frac{d^3}{dt^3}\frac{t^4}{t^2 + 4}\right|_{t=1} + O(s^2) = -\frac{576}{625} s + O(s^2).
\end{equation}

\emph{A family with a prescribed component of the Cartan tensor.} We choose $g_1$ so that it vanishes to third order at the points where we compute the tensor. Then the third derivative can be read off directly. Write $p = (p_1, p') \in \R \times \R^{n-1}$. Fix a compactly supported smooth even function $\kappa : \R \to \R$ that is equal to $(t - 1)^3$ near $t = 1$. For $b \in C^\infty_{\mathrm{odd}}(S^{n-2})$ put
\begin{equation}\label{eq:g1b}
  g_{1, b}(p) := |p'|\, b\!\left(\frac{p'}{|p'|}\right) \kappa\!\left(\frac{p_1}{|p'|}\right) \quad (p' \neq 0), \qquad g_{1, b}(p) := 0 \quad (p' = 0).
\end{equation}
Since $\kappa$ has compact support, $g_{1, b}$ is smooth on $\R^n \setminus 0$. It is positively $1$-homogeneous, and it is odd because $b$ is odd and $\kappa$ is even. Let $\Phi_s$ and $F_s$ be the maps and metrics obtained from $g_1 = g_{1, b}$. If $|s| \le 1$ and $b$ lies in a small $C^3$-neighborhood $\mathcal{U}$ of $0$, then $\Phi_{-s}$ is $C^2$-close to the identity on $S_{g_0}^* M_0$, and $F_s$ is a smooth strongly convex metric. We consider only such $s$ and $b$.

Fix $\omega \in S^{n-2}$. At the point $q = (1, \omega)$ the function $g_{1, b}$ vanishes to third order, so $\Phi_{-s}(0, p) = p + O(|p - q|^3)$. In particular $D_p H_s(0, q) = q$ and $D_p^2 H_s(0, q) = I_n$, as for $H_0$. On the line $p = (1 + t, \omega)$ with small $|t|$, equation~\eqref{eq:fiber-ode} becomes $\dot{t} = b(\omega) t^3$, so the first coordinate of $\Phi_{-s}(0, (1 + t, \omega))$ is $1 + t + s b(\omega) t^3 + O(t^5)$, and $\partial_{p_1}^3 H_s(0, q) = 6 s b(\omega)$. We differentiate the relation $D_v^2 L_s(0, v) = (D_p^2 H_s(0, p))^{-1}$, where $v = D_p H_s(0, p)$, at $p = v = q$. Since both Hessians are $I_n$ there, $D_v^3 L_s(0, q) = -D_p^3 H_s(0, q)$. Thus
\begin{equation}\label{eq:cartan-proof}
  (C_s)_{111}\bigl(0, (1, \omega)\bigr) = \frac{1}{2}\partial_{v_1}^3 L_s\bigl(0, (1, \omega)\bigr) = -3 s b(\omega)
\end{equation}
for every $\omega \in S^{n-2}$. We put $F_b := F_1$ for $b \in \mathcal{U}$. Then~\eqref{eq:cartan-proof} with $s = 1$ is~\eqref{eq:cartan-exact}, and it shows that $b \mapsto F_b$ is injective. If $b \neq 0$, the Cartan tensor of $F_b$ is not zero, so $F_b$ is not isometric to a Riemannian metric.

\emph{The two volumes.} Let $F$ be a reversible Finsler metric on $M$. The unit ball $K_x$ of $F$ is a symmetric convex body, and $K_x^\circ$ is its polar body. By the Blaschke--Santal\'o inequality~\cite[Theorem~1, Equation~(3.1)]{BK14}, $|K_x|\,|K_x^\circ| \le \omega_n^2$, with equality if and only if $K_x$ is an ellipsoid. We integrate over $M$ and obtain Dur\'an's inequality $\Vol_{\mathrm{HT}}(M, F) \le \Vol_{\mathrm{BH}}(M, F)$~\cite{Dur98}, with equality if and only if $F$ is Riemannian, because $|K_x|\,|K_x^\circ|$ depends continuously on $x$. If $b \neq 0$, then $F_b$ is not Riemannian, so the inequality is strict, which is~\eqref{eq:vol-sep}.
\end{proof}

\section{Riemannian metrics: proof of Theorem~\ref{thm:riem} and Corollary~\ref{cor:orbifold}}\label{sec:barycenter}

\begin{proof}[Proof of~\eqref{eq:riem-sym}]
Suppose first that $h_{m_L}(\phi_1) = h_{\mathrm{top}}(\phi_1)$. We argue as in the last step of~\cite[Section~9]{Ope26}, with the theorem of Freire and Ma\~n\'e in place of Manning's. By Theorem~\ref{thm:finsler-rigidity} there is a closed negatively curved locally symmetric manifold $(M_0, g_0)$ with the same volume, the same topological entropy, and an isomorphic fundamental group. Neither metric has conjugate points, so for both of them the volume entropy equals the topological entropy~\cite{FM82}. Both manifolds are aspherical, so the isomorphism is induced by a homotopy equivalence $M \to M_0$. Consider all closed Riemannian manifolds that are homotopy equivalent to $M_0$ and have the volume of $(M_0, g_0)$. By the theorem of Besson, Courtois, and Gallot~\cite{BCG95}, and by Ruan's theorem~\cite{Rua24} for the Cayley hyperbolic plane, the volume entropy is smallest for $(M_0, g_0)$, and only manifolds isometric to $(M_0, g_0)$ attain the minimum. Hence $(M, g)$ is isometric to $(M_0, g_0)$, and $\nabla_g R_g = 0$. If $M$ is not orientable, we apply this to the orientation double covers. The isometry of the covers is unique in its homotopy class, so it descends.

Conversely, let $(M, g)$ be a closed connected smooth Riemannian manifold ($n \ge 3$) with Anosov geodesic flow and $\nabla_g R_g = 0$. Its universal cover $(Z, g)$ is complete and hence globally symmetric. Since there are no conjugate points (Proposition~\ref{prop:trans}), $(Z, g)$ has no factor of compact type. It also contains no flat of dimension two, since a geodesic in a flat carries a bounded parallel normal Jacobi field, which cannot occur for an Anosov flow. Hence $(Z, g)$ is a rank-one symmetric space of noncompact type, which has strictly negative curvature. We apply the converse part of Theorem~\ref{thm:finsler-rigidity} to the identity map and obtain $h_{m_L}(\phi_1) = h_{\mathrm{top}}(\phi_1)$.
\end{proof}

The formula~\eqref{eq:exact-marking} says that every strict contact conjugacy $\Psi$ comes from an isometry, up to a shift of time.

\begin{proof}[Proof of~\eqref{eq:exact-marking}]
Let $\Psi : S_g^* M \to S_{g_0}^* M_0$ be a strict contact conjugacy as in Theorem~\ref{thm:finsler-rigidity}. By that theorem $\Vol(M, g) = \Vol(M_0, g_0)$, and we have just seen that $(M, g)$ is locally symmetric of negative curvature. Since $n \ge 3$, Mostow's rigidity theorem~\cite{Mos73} says that the isomorphism $\pi_1(M) \to \pi_1(M_0)$ induced by $\Psi$ is also induced by a map $P : (M, g) \to (M_0, g_0)$ that is an isometry up to a constant factor. The volumes agree, so the factor is $1$ and $P$ is an isometry.

Let $Z$ and $Y$ be the universal covers of $M$ and $M_0$. We lift $\Psi$ and $P$ to maps $\widetilde{\Psi} : S_g^* Z \to S_{g_0}^* Y$ and $\widetilde{P} : Z \to Y$ that are equivariant for the same isomorphism of fundamental groups, and we define $\widetilde{P}_\#$ as in~\eqref{eq:exact-marking}. The distance in $Y$ between the base points of $\widetilde{\Psi}(v)$ and $\widetilde{P}_\#(v)$ is a continuous $\pi_1(M)$-invariant function of $v \in S_g^* Z$, so it is bounded. Now fix $v$. Since both maps commute with the flows, the base points of $\widetilde{\Psi}(\phi_t v)$ and $\widetilde{P}_\#(\phi_t v)$, $t \in \R$, form two unit-speed geodesics in $Y$ that stay at bounded distance for all $t \in \R$. In negative curvature, two such geodesics agree up to a shift of time, so $\widetilde{\Psi}(v) = \phi_{\tau(v)}^{g_0}(\widetilde{P}_\#(v))$ for a unique number $\tau(v)$.

Since $|\tau(v)|$ is the distance between the two base points, $\tau$ is bounded, and by uniqueness it is continuous. It is invariant under $\pi_1(M)$, so it descends to $S_g^* M$. Since $\widetilde{\Psi}$ and $\widetilde{P}_\#$ commute with the flows, $\tau$ is also invariant under the flow. As $\phi_t$ is topologically transitive (Lemma~\ref{lem:prelim}(2)), $\tau$ is a constant $\tau_0$, which proves~\eqref{eq:exact-marking}.
\end{proof}

Appendix~\ref{app:visual} contains a second proof of local symmetry and of~\eqref{eq:exact-marking}. It constructs the isometry directly from $\Psi$, by the barycenter method of~\cite{BCG95}.

\begin{proof}[Proof of Corollary~\ref{cor:orbifold}]
Passing to a further finite cover if needed, we may assume that $\Pi$ is normal, with finite deck group $G$. The geodesic flow of $(M, \tilde{g})$ maps onto the orbifold flow, and each fiber has at most $|G|$ points. As in the proof of Lemma~\ref{lem:prelim}(1), with $|G|$ in place of $2$, every invariant probability measure upstairs has the same entropy as its image. Every invariant probability measure on the orbifold side is such an image, so by the variational principle the topological entropies agree as well. Hence $h_{m_L} = h_{\mathrm{top}}$ holds on $(O, g)$ if and only if it holds on $(M, \tilde{g})$. By Theorem~\ref{thm:riem} this means that $(M, \tilde{g})$, and therefore $(O, g)$, is locally symmetric of negative curvature.
\end{proof}

\section{Volume growth and closed geodesics: proof of Theorem~\ref{thm:thermo}}\label{sec:thermo}

The proof rests on two propositions, which we prove in Appendix~\ref{app:thermo}. The first compares the growth of balls in the universal cover $Z$ with the growth of the number of orbits.

\begin{proposition}\label{prop:volume}
The limit $h_{\mathrm{vol}}(F)$ in~\eqref{eq:hvol} exists, does not depend on the lifted volume or on $o$, and equals $h_{\mathrm{top}}(\phi_1)$.
\end{proposition}

We get the upper bound for $h_{\mathrm{vol}}(F)$ in the usual way: orbits that start near a spanning set cover the ball. For the lower bound we need two geodesic segments of nearly equal length to stay close together when their endpoints are close. In nonpositive curvature this comes from convexity of the distance, and here we get it from the expansion estimate~\eqref{eq:polar-exp}.

The second proposition is the central limit theorem of Cantrell and Sharp~\cite{CS21} for closed orbits. Let $J$ be the function of Proposition~\ref{prop:conormal}, so that $A(\gamma) = \int_\gamma J$ for every closed geodesic $\gamma$, and put $c = \int_\Sigma J\,d\mu_{\mathrm{BM}}$.

\begin{proposition}\label{prop:orbits-equal}
Suppose that $A(\gamma)$ is not a constant multiple of $\ell(\gamma)$. Then there is a number $\sigma > 0$ such that, for every $\Delta > 0$, $T^{-1/2}(A(\gamma) - c\,\ell(\gamma))$ converges in distribution under $\mu_{T, \Delta}^*$ to $\mathcal{N}(0, \sigma^2)$ as $T \to \infty$.
\end{proposition}

This is the case $\psi = 0$ of Proposition~\ref{prop:orbits}.

\begin{proof}[Proof of Theorem~\ref{thm:thermo}]
Part~(1) is Proposition~\ref{prop:volume}, together with $h_{\mathrm{top}}(\phi_1) > 0$ from Proposition~\ref{prop:conormal}(1).

\emph{The equivalences.} Theorem~\ref{thm:thermo}(1), the uniqueness of $\mu_{\mathrm{BM}}$, and Theorems~\ref{thm:finsler-rigidity} and~\ref{thm:riem} show that (i), (ii), (iii), and (v) are equivalent. If (i) holds and $h = h_{\mathrm{top}}(\phi_1)$, then $J = h + XU$ by Proposition~\ref{prop:conormal}(2), so $A(\gamma) = h\,\ell(\gamma)$ for every closed geodesic $\gamma$, which is~(iv). Conversely, suppose that there is a number $b$ with $A(\gamma) = b\,\ell(\gamma)$ for every $\gamma$. By Liv\v{s}ic's theorem $J = b + Xf$ for a function $f$. Hence $0 = P_{\mathrm{flow}}(-J) = h_{\mathrm{top}}(\phi_1) - b$ and $h_{m_L}(\phi_1) = \int_\Sigma J\,dm_L = b$, and (i) holds.

\emph{Small intervals.} Suppose that these conditions fail. Then (iv) fails, and~\eqref{eq:clt-orbits} is Proposition~\ref{prop:orbits-equal}. We deduce~\eqref{eq:subdiff-zero}. Since the distribution function of $\mathcal{N}(0, \sigma^2)$ is continuous, the distribution functions converge uniformly on $\R$. Let $r(T) = o(\sqrt{T})$. For $\gamma \in \mathcal{P}^*(T, \Delta)$ we have $T < \ell(\gamma) \le T + \Delta$. If $|A(\gamma) - a| \le r(T)$, then $T^{-1/2}(A(\gamma) - c\,\ell(\gamma))$ therefore lies in the interval with center $T^{-1/2}(a - c T)$ and radius $T^{-1/2}(r(T) + |c| \Delta)$. The center does not depend on $\gamma$, and the radius tends to $0$. So the mass of these intervals tends to $0$, uniformly in $a$.
\end{proof}

\section{Discussion}\label{sec:discussion}

With Remark~\ref{rem:surfaces}, Katok's question is answered for all closed Riemannian manifolds with Anosov geodesic flow. We close with four problems beyond this setting. The first concerns reversibility, which our proof uses in several places: the geometry of Section~\ref{sec:endpoints} uses the symmetry of the distance, we obtain the form $w$ of Proposition~\ref{prop:conormal}(3) from $u$ by the flip $\iota$, and the flip also enters the proof of Proposition~\ref{prop:input}. There it shows that two subbundles have the same rank~\cite[Proposition~6.11]{Ope26}, and for this step we know no substitute. The last step, where we remove the homomorphism $c$, needs only entropy equality.

The known irreversible examples also suggest that entropy equality forces rigidity. If we add to a locally symmetric metric a small closed $1$-form that is not exact, we get an irreversible Finsler metric with smooth $E^s$ and $E^u$ and with $c \neq 0$. Its Liouville entropy is strictly smaller than its topological entropy, by the argument for~\eqref{eq:c-zero}. We therefore expect the following.

\begin{conjecture}[Irreversible Finsler metrics]\label{conj:irreversible}
Let $(M, F)$ be a closed connected smooth strongly convex Finsler manifold of dimension $n \ge 3$, not necessarily reversible, with Anosov geodesic flow. If $h_{m_L}(\phi_1) = h_{\mathrm{top}}(\phi_1)$, then the geodesic flow is strictly contact $C^\infty$-conjugate to the geodesic flow of a closed negatively curved rank-one locally symmetric Riemannian manifold.
\end{conjecture}

The missing step is the smoothness of $E^s$ and $E^u$. The same step is missing for contact flows that do not come from a metric.

\begin{question}[Contact Anosov flows]\label{q:contact}
Let $\phi_t$ be a contact Anosov flow on a closed manifold of dimension at least five, and suppose that its contact volume has maximal entropy. Are $E^s$ and $E^u$ smooth?
\end{question}

In dimension three, Foulon's theorem~\cite{Fou01} answers this. In higher dimensions our proof does not apply, because the geometry of Section~\ref{sec:endpoints} uses the base manifold.

A complete Riemannian orbifold without conjugate points is the quotient of a manifold by a discrete group of isometries~\cite[Lemma~2.1]{LT10}, but we do not know whether this group always has a torsion-free subgroup of finite index. We expect that Corollary~\ref{cor:orbifold} does not need one. We call the geodesic flow of an orbifold Anosov if its lift to the unit cotangent bundle of the universal cover is uniformly hyperbolic.

\begin{conjecture}[Orbifolds]\label{conj:orbifolds}
Let $(O, g)$ be a closed connected Riemannian orbifold of dimension $n \ge 3$ whose geodesic flow is Anosov. If $h_{m_L}(\phi_1) = h_{\mathrm{top}}(\phi_1)$, then $(O, g)$ is locally symmetric of negative curvature.
\end{conjecture}

The geometry of Section~\ref{sec:endpoints} takes place on the universal cover and needs only a cocompact group of isometries. The facts from thermodynamic formalism and the classification in~\cite{BFL92}, however, are stated for flows on closed manifolds.

The last question concerns other energy levels. Let $\Sigma$ be a regular, fiberwise star-shaped energy level of a Tonelli Hamiltonian $H$ on $T^*M$, with Anosov flow. This flow is a time change of the Reeb flow of $p\,dx|_\Sigma$, and it preserves the smooth measure induced by $H$. The measure can have maximal entropy even if the Reeb flow is not conjugate to that of a locally symmetric manifold. An example is the level $\tfrac{1}{2}$ of $H(x, p) = \tfrac{1}{2}|p - \beta(x)|^2$, with the $1$-form $\beta$ added to the metric above. The translation $p \mapsto p - \beta(x)$ carries the flow of $X_H$ to the geodesic flow, whereas the Reeb flow is the irreversible flow with $c \neq 0$. If $\dim M = 2$ and the entropy is maximal, then the flow of $X_H$ is smoothly conjugate to an algebraic flow~\cite[Theorem~A]{DLVY20}.

\begin{question}[Energy levels]\label{q:tonelli}
Let $\dim M \ge 3$, and suppose that the measure induced by $H$ on $\Sigma$ has maximal entropy for the flow of $X_H$. Is this flow smoothly conjugate, up to a constant change of time, to the geodesic flow of a closed locally symmetric manifold of negative curvature?
\end{question}

\FloatBarrier
\appendix
\section{\texorpdfstring{The analysis of~\cite{Ope26} without negative curvature}{The analysis of OpenAI (2026) without negative curvature}}\label{app:trace}

This appendix supplies the details for Section~\ref{sec:smooth}. The first three parts check what we take from~\cite{Ope26}, and they are meant to be read next to that paper. The last part, the proof of Proposition~\ref{prop:q-smooth}, can be read on its own, apart from the results that it quotes. Table~\ref{tab:trace} lists the places where~\cite{Ope26} uses negative curvature, and what replaces each of them here. Sections~3--6 and~7.1--7.5 of~\cite{Ope26} do not use curvature, apart from the facts recalled in Section~2 there.

\begin{table}[ht]
\centering
\caption{Uses of negative curvature in~\cite{Ope26} and their replacements.}
\label{tab:trace}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabularx}{\textwidth}{>{\raggedright\arraybackslash}p{4.4cm} >{\raggedright\arraybackslash}p{4.3cm} >{\raggedright\arraybackslash}X}
\toprule
\textbf{Use of negative curvature in~\cite{Ope26}} & \textbf{Role in the proof} & \textbf{Replacement here} \\
\midrule
Section~2: hyperbolicity, smooth bounds along leaves, absolute continuity, ergodicity & Regularity of the foliations, and an ergodic time map $f = \phi_T$ & Lemma~\ref{lem:prelim}(2) and~(3), based on~\cite{FH19} \\
\addlinespace
Section~2: entropy of the oriented double cover, by volume growth & Reduction to oriented $M$ & Lemma~\ref{lem:prelim}(1) \\
\addlinespace
Section~2.2: positive definite unstable Riccati tensor & The forms $u$ and $w$ & Proposition~\ref{prop:conormal}, where $d\alpha$ replaces the Riccati tensor \\
\addlinespace
Sections~7.6 and~8.1: boundary at infinity, continuity and convexity of Busemann functions & Exclusion of alternative~(b), and definition of $q$ & Propositions~\ref{prop:busemann} and~\ref{prop:vis}, Theorem~\ref{thm:endpoint}, and inequality~\eqref{eq:cal-tri} \\
\addlinespace
Section~8.2: bounds for Hessians of Busemann functions, and $U(v) + U(-v) > 0$ & Coordinates near a weak stable leaf & Proposition~\ref{prop:busemann}(1) and~(5), and the coordinate~\eqref{eq:cov-ang} \\
\addlinespace
Lemma~8.7: Jacobians of horospherical holonomy & Bounded change of volume under holonomy & Lemma~\ref{lem:prelim}(2) \\
\addlinespace
Theorem~8.8: direction spheres are transverse to weak unstable leaves & Surjectivity of $dq$ & Proposition~\ref{prop:trans} \\
\addlinespace
Section~9: \cite[Theorem~2]{BFL92}, and Manning's theorem for $K < 0$ & Classification of the flow, and isometry of the metrics & \cite[Theorem~1bis]{BFL92} and~\eqref{eq:c-zero} in Section~\ref{sec:classify}; Section~\ref{sec:barycenter} \\
\addlinespace
Section~9: $M$ is aspherical & Homotopy equivalence between $M$ and $M_0$ & Proposition~\ref{prop:busemann}(4) \\
\addlinespace
Section~9: exclusion of products, compact type, and flats & The converse & End of the proof of Theorem~\ref{thm:riem} \\
\bottomrule
\end{tabularx}
\end{table}

\subsection*{The input from Sections~3--6 of~\texorpdfstring{\cite{Ope26}}{OpenAI (2026)}}
We go through these sections and check that their hypotheses hold here. This completes the proof of Proposition~\ref{prop:input}.

\emph{The data.} Proposition~\ref{prop:conormal} gives the forms $u$ and $w = \iota^* u$ with~\eqref{eq:uw}, where $h > 0$. In a flow box with $\alpha = d\tau + \theta(p)$ we have $u = e^{-h\tau} u(p)$ and $w = e^{h\tau} w(p)$, and $d\theta$ is symplectic. Lemma~\ref{lem:prelim} gives the smooth bounds along the leaves, the exponential decay, the absolute continuity, and the ergodicity. As in~\cite[Section~2.1]{Ope26}, typical points are chosen as follows. Let a set of full measure be given. In a countable atlas of foliation boxes one keeps only those points for which almost every point of the plaque lies in the given set. Then one intersects over countable refinements, transported boxes, and integer iterates.

\emph{\cite[Section~3]{Ope26}} constructs normal coordinates for the finite jets of leaves and densities. It uses that the two leaves through $v$ project to transverse Lagrangian submanifolds of a transversal to the flow, and that the height of the transversal can be chosen to vanish on both. This holds for every contact Anosov flow. The logarithm $c$ of the background density in~\cite[(3.1)]{Ope26} is smooth along each of the two axes, because $u \wedge w = c_*(d\alpha)^m$, and it is extended by $c(x, y) = c(x, 0) + c(0, y) - c(0, 0)$. If a symplectic map $(A, B)$ of transversals preserves the stable axis, then
\[
  D_x B(x, 0) = 0 \qquad \text{and} \qquad D_y B(x, 0) = (D_x A(x, 0))^{-T}.
\]
The second relation is~\cite[(3.3)]{Ope26}. From these relations and $f^* u = e^{-hT} u$ one obtains the transformation rule~\cite[(3.4)]{Ope26}, and then~\cite[Lemma~3.1]{Ope26} by the uniform bounds for one step. Lemmas~3.3 and~3.4 of~\cite{Ope26} are general statements about linear cocycles. Lemmas~3.5 and~3.6 and Corollary~3.7 there follow from these three lemmas and the multiplicative ergodic theorem. In~\cite[Lemma~3.6]{Ope26} the coordinate change is polynomial and its inverse is analytic, but only in the jet variables. So no analyticity of $F$ is needed.

\emph{\cite[Section~4]{Ope26}} finds the polynomial relations that the jets of the leaves and of the densities satisfy. The affine spans of all solutions form two formal fields of affine spaces of $m$-covectors, one containing $u$ and the other containing $w$~\cite[Theorem~4.1]{Ope26}. The proof uses the normal coordinates, the uniform bounds along leaves, recurrence, absolute continuity, and ergodicity. It also uses that $\iota$ exchanges the two foliations and the two forms and maps $\alpha$ to $-\alpha$. The contraction in~\cite[Lemma~4.10]{Ope26} needs only~\cite[(3.3)]{Ope26} and the contraction on $E^s$. All of this is available here.

\emph{\cite[Section~5]{Ope26}} studies the formal vector fields that preserve $\alpha$ and both families. It shows that the dilation, corrected by the multiple $-T X$ of the flow direction, is one of them~\cite[Lemma~5.1 and Proposition~5.2]{Ope26}, proves a trace identity with the constant $h$~\cite[Lemma~5.3]{Ope26}, which is used with the constant $-h$ in~\cite[(5.12)]{Ope26}, and transports these fields along entire typical leaves~\cite[Lemma~5.4 and Propositions~5.5--5.8]{Ope26}. This uses the contact form, $h > 0$, the smoothness of the families along the leaves, and ergodicity.

\emph{\cite[Section~6]{Ope26}} is algebraic. From the properties~(i)--(iv) listed on~\cite[p.~34]{Ope26}, which the previous section there provides, it derives the two alternatives~\cite[Theorem~6.12]{Ope26}. In the second one, there is a nonzero plane $P'$ inside $P$, the sum of the irreducible submodules of a natural representation on $P$~\cite[Proposition~6.7]{Ope26}. The flip enters in~\cite[Proposition~6.11]{Ope26}. It preserves $m_L$ and $P'$, and it exchanges $P^s = P' \cap E^s$ and $P^u = P' \cap E^u$. By ergodicity the ranks of $P^s$ and $P^u$ are constant almost everywhere, so they are equal. Their sum is the rank of $P'$, which is positive. Hence both ranks are positive. The flat connection is constructed in~\cite[Lemmas~7.1--7.2]{Ope26}.

\subsection*{Regularity along the leaves}
We now state the properties of the formal objects in Proposition~\ref{prop:input} that are used in the rest of this appendix. A formal subbundle that is given at the points of a leaf is \emph{holonomic} along the leaf if its coefficients are smooth functions on the leaf and the derivative of each coefficient along the leaf is given by the coefficients of the next order.

We also need a formal scaling that separates $E^u$ from $E^s$. Let $f = \phi_T$ be an ergodic time map, and let $\lambda_1, \dots, \lambda_{2m}$ be its Lyapunov exponents on $\ker\alpha$. At typical points $v$ there are formal symplectic coordinates $q_1, \dots, q_{2m}$ on a transversal to the flow with the following property~\cite[Lemma~5.1]{Ope26}. The Taylor series of $f$ from the transversal at $v$ to the one at $f(v)$, written in these coordinates, commutes with the linear vector field $\sum_i \lambda_i q_i \partial_{q_i}$. We call this vector field the \emph{dilation}. Its eigenvalues are positive on $E^u$ and negative on $E^s$. Here we identify $\ker\alpha$ with the tangent spaces of the transversal.

\begin{proposition}[Supplement to Proposition~\ref{prop:input}, {\cite{Ope26}}]\label{prop:supplement}
In both alternatives of Proposition~\textup{\ref{prop:input}}, the formal objects are equivariant under $f$, and they are holonomic along entire typical strong and weak leaves. Their coefficients of each order are measurable. On compact parts of typical leaves they are bounded, and the bounds depend measurably on the leaf. In alternative~\textup{(a)}, the formal subbundles are invariant under the dilation.
\end{proposition}

\begin{proof}
These statements are part of the results that we quoted for Proposition~\ref{prop:input}.
\end{proof}

\subsection*{The constructions in Lemma~\ref{lem:rectangle}}
We equip $S$ with the lift of a fixed smooth Riemannian metric on $\Sigma$. It is complete, its injectivity radius has a positive lower bound, and in suitable charts its derivatives of each order are bounded. We use this metric for all exponential maps, orthogonal projections, and distances inside leaves that occur in~\cite[Sections~7.2--7.5]{Ope26}. In particular, no exponential map of the Finsler metric is used, which would not be smooth at the zero vector.

With this choice, the complete proper ray comes from~\cite[Lemmas~7.1--7.4 and Proposition~7.5]{Ope26}. The proofs use the flat connection and the recurrence of typical points, which takes place in $\Sigma$ (Lemma~\ref{lem:prelim}(2)). The maps $\mathcal{R}_a$ come from~\cite[Lemmas~7.6--7.10 and Propositions~7.11--7.12]{Ope26}, and the statement on parallel vectors is~\cite[Lemma~7.13 and Proposition~7.14]{Ope26}. The proofs use smooth charts of $S$, uniform hyperbolicity, and formal identities for parallel fields. None of them uses curvature.

\begin{proof}[Proof of Proposition~\textup{\ref{prop:q-smooth}}]
We use the notation introduced before the proposition. We add a constant to $b_\eta$ so that $A_{\mathrm{all}} = \{N_\eta(x) : b_\eta(x) = 0\}$, and we put $B = \{\phi_s a : a \in A,\; s \in \R\}$.

\emph{Formal derivatives of $q$ along $B$.} By~\cite[Lemma~8.1]{Ope26}, invariance under the dilation forces the formal subbundle with center value $E^u$ to be tangent to the weak unstable leaf through the point. It follows that the Taylor coefficients of the weak unstable leaves are smooth and holonomic along each typical strong stable leaf, and hence along each typical weak stable leaf. By~\cite[Lemma~8.2]{Ope26} one can invert these Taylor series. So we have formal derivatives of $q$ of all orders at the points of $B$, which are holonomic along $B$, equivariant under the flow, and formally constant along the weak unstable leaves.

\emph{Coordinates near the weak stable leaf.} The leaf $N_\eta(Z)$ is the graph of $x \mapsto p_\eta(x)$. For $(x, p) \in S$ near this graph we put
\begin{equation}\label{eq:cov-ang}
  \rho(x, p) := N_\eta(x), \qquad y(x, p) := \bigl(p - p_\eta(x)\bigr)\big|_{\ker p_\eta(x)} \in \bigl(\ker p_\eta(x)\bigr)^*.
\end{equation}
The restriction of $y$ to the sphere $S_{F, x}^* Z$ has an invertible differential at $p_\eta(x)$. Indeed, a covector that vanishes on $\ker p_\eta(x)$ is a multiple of $p_\eta(x)$, and the line $\R p_\eta(x)$ is transverse to the strictly convex sphere $S_{F, x}^* Z$. By Proposition~\ref{prop:busemann}(1), $\rho$ and $y$ are therefore smooth coordinates near $N_\eta(Z)$, with uniform bounds. We never differentiate in $\eta$.

Next we describe the weak unstable leaves in these coordinates. At points with $y = 0$ we have $\ker Dy = T(N_\eta(Z)) = E^s \oplus \R X$. Moreover, at these points $d(b_\eta \circ \pi) = -\alpha$ on all of $TS$. Since $\alpha(X) = 1$ and $\alpha = 0$ on $E^u$, the intersection of the weak unstable leaf with $\{b_\eta = r\}$ is tangent to $E^u$ there. Since $TS = E^u \oplus (E^s \oplus \R X)$, the map $Dy$ is uniformly invertible on $E^u$. By the inverse function theorem and the uniform bounds along the leaves, this intersection is a graph
\begin{equation}\label{eq:height-graph}
  s = g_{s_0, r}(y), \qquad g_{s_0, r}(0) = s_0,
\end{equation}
over a ball of fixed radius. Here $s$ denotes coordinates on the level $\{b_\eta = r\}$ in $Z$. The derivatives of $g_{s_0, r}$ of each order are bounded uniformly. This replaces~\cite[(8.2)]{Ope26}.

\emph{Points of $U$ approach the leaf.} Let $K \Subset U$ be compact. We claim that there are $\kappa > 0$, $C < \infty$, and a compact set $K_B \subset B$ such that for all large $k$ and all $v \in K$
\begin{equation}\label{eq:approach}
  |y(f^{-k} v)| \le C e^{-\kappa k} \qquad \text{and} \qquad f^k \rho(f^{-k} v) \in K_B,
\end{equation}
and such that $f^k N_\eta(s) \in K_B$ also for all points $s = g_{s_0, r}(y)$ of the graph~\eqref{eq:height-graph} through $f^{-k} v$ with $y$ on the segment from $0$ to $y(f^{-k} v)$. This is~\cite[Lemma~8.3]{Ope26}, and we give the proof in the present setting.

For $v \in K$ let $\zeta = v^-$, $\tau(v) := b_\zeta(\pi v) - b_\zeta(\pi a(v))$, and $z(v) := \phi_{\tau(v)} a(v)$. The function $\tau$ is continuous, and hence bounded on $K$. The points $v$ and $z(v)$ lie in one strong unstable leaf, and their base points have bounded distance. By Proposition~\ref{prop:busemann}(5) their distance inside the leaf is bounded. We apply $f^{-k} = \phi_{-kT}$ and obtain $d_u(f^{-k} v, f^{-k} z(v)) \le C e^{-\kappa k}$. Since $f^{-k} z(v) \in N_\eta(Z)$, this implies the first statement in~\eqref{eq:approach}, and also
\begin{equation}\label{eq:eps-k}
  \varepsilon_k(v) := b_\eta\bigl(\pi f^{-k} v\bigr) - b_\eta\bigl(\pi f^{-k} z(v)\bigr) = O(e^{-\kappa k}).
\end{equation}
Put $a_k(v) := \phi_{-kT + \tau(v) - \varepsilon_k(v)} a(v) \in B$. Since $b_\eta(\pi\phi_s w) = b_\eta(\pi w) - s$ for $w \in N_\eta(Z)$, we get $b_\eta(\pi a_k(v)) = b_\eta(\pi f^{-k} z(v)) + \varepsilon_k(v) = b_\eta(\pi f^{-k} v)$. The points $a_k(v)$ and $f^{-k} v$ lie in one weak unstable leaf, at distance $O(e^{-\kappa k})$ inside it, and at the same height. So $a_k(v)$ is the point where the graph~\eqref{eq:height-graph} through $f^{-k} v$ meets $\{y = 0\}$. Its image $f^k a_k(v) = \phi_{\tau(v) - \varepsilon_k(v)} a(v)$ stays in a compact subset of $B$. By the bounds for the graphs, the points with coordinates $g_{s_0, r}(\theta y(f^{-k} v))$ lie in the strong stable leaf of $a_k(v)$, at distance $O(e^{-\kappa k})$ from $a_k(v)$ inside this leaf. Since $f^k$ contracts strong stable leaves, their images stay in a compact subset of $B$ as well. This proves the claim. It also holds on a compact neighborhood of $K$ in $U$.

\emph{Convergence.} Let $q_l$ be the homogeneous part of degree $l$, in the variable $y$, of the Taylor series of $q$ at the points of $B$. With the coordinates~\eqref{eq:cov-ang}, the graphs~\eqref{eq:height-graph}, and the estimates~\eqref{eq:approach}, the proofs of~\cite[Lemmas~8.4--8.5 and Proposition~8.6]{Ope26} apply without change. They show the following. For every order $j \ge 1$ and every compact $K \Subset U$ there is a degree $R$ such that the functions
\[
  p_{k, R}(v) = \sum_{l=0}^R q_l\bigl(\rho(f^{-k} v)\bigr)\bigl[y(f^{-k} v), \dots, y(f^{-k} v)\bigr]
\]
converge to $q$ in $C^j(K)$ as $k \to \infty$. Hence $q$ is of class $C^\infty$ on $U$.
\end{proof}

\FloatBarrier
\section{Proofs for Sections~\ref{sec:prelim} and~\ref{sec:endpoints}}\label{app:prelim}

\begin{proof}[Hypotheses of~\textup{\cite[Theorem~4.8]{CGIP03}} in Proposition~\textup{\ref{prop:trans}}]
Identify $N = T^* M \setminus 0$ with $\Sigma \times \R$ via $p \mapsto (p / F^*(p), \log F^*(p))$ and give $N$ the resulting complete product Riemannian metric. This verifies the completeness hypothesis of~\cite[Section~3]{CGIP03}. The $(2n-2)$-form $\omega^{n-1} = d(\lambda \wedge (d\lambda)^{n-2})$ is exact on $N$ and hence on $\Sigma$. Even if $M$ is non-orientable, $N$ is oriented by $\omega^n$ and $\Sigma$ is oriented by $\iota_Y \omega^n$ for any transverse vector field $Y$. Stokes's theorem in~\cite[Proposition~3.1]{CGIP03} therefore holds on $\Sigma$. Moreover, $\Sigma = H^{-1}(\tfrac{1}{2})$ is compact and connected, its Hamiltonian flow is complete, and compactness gives the bounding condition of~\cite[Section~4.2]{CGIP03}. Since $\partial_{pp}^2 H(x, p) > 0$ along $\Sigma$, the local calculation in~\cite[Lemma~A.1]{CGIP03} needs only a neighborhood of $\Sigma$ in $N$ (with no smoothness at the zero section) and shows that $(H, \Sigma, V)$ is optical with respect to $V$.

By~\cite[Lemma~4.10]{CGIP03}, the invariant weak bundles $E^{cs} := E^s \oplus \R X$ and $E^{cu} := E^u \oplus \R X$ form continuous Lagrangian sections $\Sigma \to \Lambda(\Sigma)$ in the Lagrangian Grassmann bundle of $(N, \omega)$. We apply~\cite[Theorem~4.8(a)--(b)]{CGIP03} to both $e = E^{cs}$ and $e = E^{cu}$ (see also~\cite[Corollary~4.11]{CGIP03}, which extends Klingenberg~\cite{Kli74}, Ma\~n\'e~\cite{Man87}, and Paternain--Paternain~\cite{PP94}). This rules out $V$-conjugate points and yields $E_z^{cs} \cap V_z = E_z^{cu} \cap V_z = \{0\}$ for every $z \in \Sigma$. Note that any $v = w + c X(z) \in E_z^{cs} \cap V_z$ with $w \in E_z^s$ obeys $0 = \alpha(v) = c$, so weak and strong vertical transversality agree on $\Sigma$. Because $\dim(E_z^i \oplus \R X(z)) = n = \dim T_{\pi(z)} M$, compactness ensures that $d\pi|_{E^i \oplus \R X}$ has uniformly bounded inverse.
\end{proof}

\begin{proof}[The polar map in Proposition~\textup{\ref{prop:trans}}]
Let $o \in Z$, $v \in S_{F, o}^* Z$, and $r > 0$, and put $p = \phi_r v$. The radial derivative $\partial_r(\pi\phi_r v) = d\pi(X(p))$ satisfies $p(d\pi(X(p))) = \alpha_p(X(p)) = 1$. On the other hand, take any $w \in T_v(S_{F, o}^* Z) = V_v \cap T_v \Sigma \subset \ker\alpha_v$. Since the flow preserves $\alpha$, we have $D\phi_r w \in \ker\alpha_p$, so $p(d\pi(D\phi_r w)) = \alpha_p(D\phi_r w) = 0$. Thus the radial direction is transverse to the images of these vectors $w$. If $d\pi(D\phi_r w) = 0$, then $D\phi_r w \in V_p$, and hence $w = 0$, because there are no $V$-conjugate points~\cite[Theorem~4.8(a) and Remark~A.2]{CGIP03}. The differential of $(v, r) \mapsto \pi(\phi_r v)$ is therefore invertible at every point of $S_{F, o}^* Z \times (0, \infty)$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:prelim}]
(1) Lift an auxiliary Riemannian metric from $\Sigma$ to the cover $\widehat{\Sigma} \to \Sigma$ of degree $d \in \{1, 2\}$. Choose $\varepsilon > 0$ below half the covering injectivity radius. If two projected orbit segments stay within $\varepsilon$ on $[0, T]$, then lifts starting within $\varepsilon$ in the same sheet stay within $\varepsilon$ upstairs on $[0, T]$. Each $(T, \varepsilon)$-Bowen ball downstairs therefore lifts to $d$ disjoint balls of the same radius upstairs, so $h_{\mathrm{top}}(\phi_1)$ is unchanged. Projecting $\widehat{m}_L$ onto $m_L$ gives $h_{\widehat{m}_L}(\widehat{\phi}_1) \ge h_{m_L}(\phi_1)$. For the reverse bound, take any finite measurable partition upstairs. Conditioned on the pullback of the downstairs Borel $\sigma$-algebra, each conditional distribution is supported on at most $d$ fiber points, so the conditional entropy of the $k$-step join is at most $\log d$. The relative entropy rate is zero, and the entropy addition formula gives $h_{\widehat{m}_L}(\widehat{\phi}_1) = h_{m_L}(\phi_1)$. Because $\alpha(E^u) = 0$, Proposition~\ref{prop:trans} shows that $d\pi$ maps $E_z^u$ isomorphically onto $\ker p$. That orients $E^u$, and $\iota$ then orients $E^s$.

(2) Fisher and Hasselblatt~\cite[Definitions~8.1.18--8.1.19 and Theorems~8.1.26--8.1.27]{FH19}, combined with the strong holonomy theorem~\cite[Theorem~12.7.5]{FH19} for a long time map, show that the strong and weak foliations of any $C^2$ volume-preserving Anosov flow are transversely absolutely continuous with locally bounded two-sided Jacobians, and that $m_L$ is ergodic. To pass from strong to weak holonomy $h$ between two smooth $m$-dimensional transversals, thicken both by a short flow interval $I$, apply the strong two-sided volume estimate to $H(a, t) = (h(a), t + \tau(a))$ on $E \times I$, and integrate over $I$ by Fubini's theorem (as in~\cite[Lemma~8.7]{Ope26}). Since $m_L$ has full support, $\phi_t$ is topologically transitive. Moreover, $L^2(m_L)$ is separable, so the flow has at most countably many nonzero angular eigenfrequencies $\lambda \in \R \setminus \{0\}$. Pick $T > 0$ such that $T\lambda \notin 2\pi\Z$ for every such $\lambda$. Then $f = \phi_T$ is ergodic: any nonconstant $f$-invariant $L^2$ function would expand along $T$-periodic flow translates into Fourier modes with frequencies in $(2\pi/T)\Z$, and only the zero mode could survive, contradicting ergodicity of $\phi_t$.

(3) We construct the leaves by the usual fixed point argument. Fix a large time $T > 0$. Along the orbit $\phi_{iT}(z)$, $i \ge 0$, we use charts adapted to the splitting $E^s \oplus (\R X \oplus E^u)$, with a norm in which $X$ is a unit vector orthogonal to $E^u$. In these charts each step has the form $(a, b) \mapsto (A_i a, B_i b) + R_i(a, b)$ with $\|A_i\| \le \lambda < 1$ and $\|B_i^{-1}\| \le 1$. The remainder $R_i$ vanishes to first order at $0$, and its derivatives of each order are bounded uniformly in $i$ and $z$. Choose $\rho \in (\lambda, 1)$ and use the norm $\sup_{i \ge 0} \rho^{-i} |(a_i, b_i)|$ for sequences. For given small $a_0$, consider the operator that maps $(a_i, b_i)_{i \ge 0}$ to the sequence with $a'_0 = a_0$, $a'_{i+1} = A_i a_i + R_i^s(a_i, b_i)$, and $b'_i = B_i^{-1}(b_{i+1} - R_i^{cu}(a_i, b_i))$. Its linear part has norm at most $\max(\lambda/\rho, \rho) < 1$. On a small ball its nonlinear part has a small Lipschitz constant and bounded derivatives of each order. So the operator has a unique fixed point there, and by the implicit function theorem the fixed point depends smoothly on $a_0$, with uniform bounds. By~\cite[Theorem~6.1.1]{FH19}, the graph $a_0 \mapsto b_0$ is the local strong stable leaf of $z$. By uniqueness and compactness this graph depends continuously on $z$ in $C^0$. Interpolation with the uniform bounds in $C^{r+1}$ shows that it depends continuously on $z$ in $C^r$ for every $r$. Reversing the time gives the strong unstable leaves, and adding the flow direction gives the weak leaves.

It remains to estimate the derivatives of $f^j$ on strong stable leaves. By the chain rule, the derivative of order $r$ of $f^{j+1}$ is a sum of terms. One of them contains the derivative of order $r$ of $f^j$ and a contracting factor. Each of the others contains a product of at least two derivatives of $f^j$ of lower positive order. By induction on $r$, all of them decay exponentially in $j$ (compare~\cite[Lemma~2.2]{Ope26}). On a weak stable leaf we use the coordinates $(y, t) \mapsto \phi_t(y)$, with $y$ in a strong stable leaf and $t$ in a bounded interval. Since $f$ commutes with the flow, $f^j$ acts only on $y$ in these coordinates. So its derivatives of each positive order stay bounded.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:conormal}]
(1) By definition $\log j_t(v) = \int_0^t J(\phi_r v)\,dr$, and $J(v)$ is the trace on $E_v^u$ of half the Lie derivative of the auxiliary metric along $X$. Because $\phi_t$ is Anosov, $E^u$ is H\"older continuous (smoothing its orthogonal projection gives a nearby smooth plane field whose forward graph transforms converge exponentially while their Lipschitz constants grow at most exponentially, balancing to a H\"older bound), so $J$ is H\"older. On any weak unstable plaque, $E^u = T W^{wu} \cap \ker\alpha$, so Lemma~\ref{lem:prelim}(3) shows that $J$ is uniformly smooth along $W^{wu}$.

In~\cite[Definition~8.4.1, Propositions~8.4.3--8.4.4, and Corollary~8.4.5]{FH19}, Fisher and Hasselblatt use the opposite sign $J_{\mathrm{FH}} := -\partial_t|_{t=0}\log|\det(D\phi_t|_{E^u})| = -J$. Applying~\cite[Propositions~8.4.3--8.4.4]{FH19} to $\Sigma$ gives $P_{\mathrm{flow}}(-J) = P_{\mathrm{flow}}(J_{\mathrm{FH}}) = 0$ and, for every small fixed Bowen radius $\varepsilon > 0$,
\begin{equation}\label{eq:bowen-vol}
  C^{-1} \le m_L\bigl(B_t(v, \varepsilon)\bigr)\, j_t(v) \le C \qquad \text{for all } v \in \Sigma \text{ and } t \ge 0,
\end{equation}
because $m_L$ and auxiliary Riemannian volume are comparable on compact $\Sigma$. Pick a finite measurable partition $\mathcal{Q}$ of $\Sigma$ with diameter small enough that points in the same atom remain within $\varepsilon$ on $[0, 1]$. For every $k \ge 1$ and $v \in \Sigma$, the $k$-step itinerary atom $\mathcal{Q}_k(v)$ lies in $B_k(v, \varepsilon)$, so~\eqref{eq:bowen-vol} yields
\[
  -\frac{1}{k}\int_\Sigma \log m_L\bigl(\mathcal{Q}_k(v)\bigr)\,dm_L(v) \ge \frac{1}{k}\int_\Sigma \log j_k(v)\,dm_L(v) - \frac{\log C}{k} = \int_\Sigma J\,dm_L - \frac{\log C}{k}.
\]
Letting $k \to \infty$ gives $h_{m_L}(\phi_1) \ge h_{m_L}(\phi_1, \mathcal{Q}) \ge \int_\Sigma J\,dm_L$. The variational principle with $P_{\mathrm{flow}}(-J) = 0$ gives $h_{m_L}(\phi_1) - \int_\Sigma J\,dm_L \le 0$, so $h_{m_L}(\phi_1) = \int_\Sigma J\,dm_L$ and $m_L$ is the unique equilibrium state of $-J$~\cite[Theorem~3.1]{Cli24}. Uniform expansion of $D\phi_t|_{E^u}$ at large times gives $\int_\Sigma J\,dm_L = t^{-1}\int_\Sigma \log j_t\,dm_L > 0$, hence $h_{m_L}(\phi_1) > 0$.

(2) Assume $h_{m_L}(\phi_1) = h_{\mathrm{top}}(\phi_1) = h$. Then $m_L$ is the unique measure of maximal entropy (equilibrium state of the zero potential on the transitive locally maximal hyperbolic set $\Sigma$~\cite[Definition~2.10]{Cli24}). By~\cite[Theorem~3.1 and Equation~(1.5)]{Cli24}, for a small fixed $\varepsilon > 0$ valid for both bounds, $m_L(B_t(v, \varepsilon))$ is comparable up to constants to $e^{-ht}$. Comparing with~\eqref{eq:bowen-vol} along $k$ repetitions of any periodic orbit $\gamma$ of period $L$ gives $k|\log j_L(\gamma) - hL| \le C'$ for all $k \ge 1$, so $\int_\gamma (J - h) = 0$ on every periodic orbit $\gamma$. The Liv\v{s}ic theorem~\cite[Theorem~7.2.1]{FH19} gives a H\"older function $U : \Sigma \to \R$, differentiable along $X$, with $J = h + XU$. For $v, w$ on a local strong unstable plaque, backward contraction and H\"older continuity give
\begin{equation}\label{eq:U-int}
  U(w) - U(v) = \int_{-\infty}^0 \bigl(J(\phi_r w) - J(\phi_r v)\bigr)\,dr.
\end{equation}
By Lemma~\ref{lem:prelim}(3), every positive leaf derivative of the integrand decays exponentially as $r \to -\infty$. We may therefore differentiate under the integral sign. The relation $XU = J - h$ gives the flow and mixed derivatives on weak unstable plaques, and interpolation shows that the derivatives of each order along the leaves are continuous on $\Sigma$.

(3) Assume $M$ is oriented. Identify $Q = \ker\alpha / E^u$ with $(E^u)^*$ via the nondegenerate pairing $[z] \mapsto d\alpha(z, \cdot)|_{E^u}$. Equip $Q$ with the volume form that has the value $1$ on the dual of each positively oriented basis of $E^u$ with volume one, pull it back to $\ker\alpha$, and extend horizontally to $T\Sigma$ by $\iota_X \nu = 0$. Because $D\phi_t$ preserves $d\alpha$, the induced map on $Q$ is the inverse transpose of $D\phi_t|_{E^u}$, so $\phi_t^*\nu = j_t^{-1}\nu$. Now set
\begin{equation}\label{eq:uw-def}
  u := e^U \nu \qquad \text{and} \qquad w := \iota^* u.
\end{equation}
Then $\phi_t^* u = e^{U \circ \phi_t - \log j_t}\nu = e^{U - ht}\nu = e^{-ht} u$, while $\phi_t^* w = \iota^*(\phi_{-t}^* u) = e^{ht} w$. Since $E^u$ and $Q$ are uniformly smooth along $W^{wu}$, so is $u$, and by symmetry $w$ is uniformly smooth along $W^{ws}$. Moreover, $E^u$ and $E^s$ are complementary inside $\ker\alpha$, so $u \wedge w$ is a nowhere-zero continuous $\phi_t$-invariant top form on $\ker\alpha$. Its ratio with $(d\alpha)^m$ is continuous and flow-invariant. Since $m_L$ is ergodic and fully supported, this ratio is constant. In flow-box coordinates $(p, \tau)$ with $X = \partial_\tau$ and $\alpha = d\tau + \theta(p)$, the relations $\phi_t^* u = e^{-ht} u$ and $\iota_X u = 0$ immediately yield $u = e^{-h\tau} u(p)$ and $w = e^{h\tau} w(p)$.
\end{proof}

\begin{proof}[Proof of Proposition~\textup{\ref{prop:busemann}(1), (2), and (5)}]
(1) Proposition~\ref{prop:trans} and Lemma~\ref{lem:prelim}(3) show that $\pi|_{\widetilde{W}^{ws}(z)}$ is a local diffeomorphism with uniformly bounded inverse differential and uniform $C^r$ plaque bounds. By the uniform inverse function theorem, there is a fixed radius $r_0 > 0$ such that every $w \in \widetilde{W}^{ws}(z)$ admits a unique local inverse branch of $\pi|_{\widetilde{W}^{ws}(z)}$ on $B(\pi(w), r_0)$. Lifting radially over each $r_0$-ball decomposes the preimage into disjoint homeomorphic sheets, so $\pi : \widetilde{W}^{ws}(z) \to Z$ is a covering map. Because $Z$ is simply connected and $\widetilde{W}^{ws}(z)$ is connected, $\pi$ is a global $C^\infty$ diffeomorphism. Uniform $C^r$ bounds on $N_\eta$ then follow directly from the plaque and inverse-differential bounds.

(2) Cover a path from $o$ to $x$ by finitely many foliation boxes. Following the leaves through these boxes shows that $(x, \eta) \mapsto N_\eta(x)$ is continuous. Following them back to $o$ shows that $z \mapsto z^+$ is continuous, and hence so is $z \mapsto z^- = (\iota z)^+$. On any fiber $S_{F, x}^* Z$, the map $\eta \mapsto N_\eta(x)$ is a continuous bijection from compact $S_o$, hence a homeomorphism. Since $z$ and $\iota z$ are distinct points in the same fiber, $z^+ \neq (\iota z)^+ = z^-$.

(5) Since $N_\eta^*\alpha = -db_\eta$, the level sets of $b_\eta$ in $N_\eta(Z)$ are tangent to $\ker\alpha \cap (E^s \oplus \R X) = E^s$. The flow maps $\{b_\eta = r\} \times \R$ diffeomorphically onto $N_\eta(Z)$, which is connected. Each level set is therefore connected, and so it is a single strong stable leaf.

For the estimate of distances, take $x, y$ with $b_\eta(x) = b_\eta(y) = r$ and $d(x, y) \le L$. Let $\sigma : [0, d(x, y)] \to Z$ be the unit-speed minimizing segment from $x$ to $y$, and put $\Gamma(s) = \phi_{b_\eta(\sigma(s)) - r}(N_\eta(\sigma(s)))$ inside $\{b_\eta = r\}$. The time shifts satisfy $|b_\eta(\sigma(s)) - r| \le L$ and $|\partial_s b_\eta(\sigma(s))| \le 1$. Uniform derivative bounds on $N_\eta$ and on $\phi_t$ for $|t| \le L$ bound the intrinsic length of $\Gamma$ by $C(L)$ (and by $C L$ when $L \le 1$). Reversing time yields the same estimate on strong unstable leaves.
\end{proof}

\begin{proof}[Proof of Proposition~\textup{\ref{prop:vis}}]
(1) Differentiate the polar map $E(v, r) = \pi(\phi_r v)$ at $(v, r) \in S_o \times (0, \infty)$ and write $p = \phi_r v$. Split any $w \in T_v S_o = V_v \cap T_v S \subset \ker\alpha_v$ uniquely as $w = s + u$ with $s \in E_v^s$ and $u \in E_v^u$. Because $E^s \cap V = \{0\}$ on compact $\Sigma$ (Proposition~\ref{prop:trans}), there are uniform constants $c, C_1 > 0$ with $|u| \ge c|w|$ and $|s| \le C_1|w|$. Apply $d\pi \circ D\phi_r$ and use the uniform inverse bound on $d\pi|_{E^u}$. This gives $|d\pi(D\phi_r u)| \ge c' e^{a r}|w|$ and $|d\pi(D\phi_r s)| \le C' e^{-a r}|w|$, so $|d\pi(D\phi_r w)| \ge \tfrac{1}{2} c' e^{a r}|w|$ once $r \ge R_0$. Since the flow preserves $\alpha$, the vector $d\pi(D\phi_r w)$ lies in $\ker p$, while $p$ takes the value $1$ on the radial vector $\partial_r E(v, r) = d\pi(X(p))$. The angular and the radial directions are therefore uniformly transverse. The auxiliary metric on $TZ$ is uniformly equivalent to $F$, so inverting $DE(v, r)$ gives~\eqref{eq:polar-exp} (compare Knieper--Peyerimhoff~\cite[Section~4.2]{KP14}).

(2) For a ray starting at $o$, $\Theta_o(c_\eta(t)) \equiv \eta$. For any ray $c(t) = \pi(\phi_t v)$ with $\eta = v^+$, Proposition~\ref{prop:busemann}(5)--(6) shows that $d(c(t), c_\eta(t - b_\eta(\pi v))) \to 0$ as $t \to \infty$, while $d(o, c(t)) \to \infty$. Integrating~\eqref{eq:polar-exp} along the short minimizing segment joining those two points yields $d_{S_o}(\Theta_o(c(t)), \eta) \to 0$. Time reversal gives the limit as $t \to -\infty$.

(3) Let $\gamma : I \to Z$ be unit-speed ($F(\dot{\gamma}) \equiv 1$) and stay outside $B_F(o, R)$ with $R \ge R_0$. For each integer $j \ge 0$, set $I_j = \{t \in I : d(o, \gamma(t)) \in [R + j, R + j + 1)\}$. For any $t_1, t_2 \in I_j$, global minimality (Proposition~\ref{prop:busemann}(4)) and reversibility give $|t_2 - t_1| = d(\gamma(t_1), \gamma(t_2)) \le d(\gamma(t_1), o) + d(o, \gamma(t_2)) < 2(R + j + 1)$. Hence $I_j$ has $1$-dimensional measure at most $2(R + j + 1)$. Integrating $\|D\Theta_o(\gamma(t))[\dot{\gamma}(t)]\| \le C e^{-a d(o, \gamma(t))}$ across $I = \bigsqcup_{j \ge 0} I_j$ gives~\eqref{eq:vis-sum}, and combining~(2) with~(3) supplies $R(\delta)$.
\end{proof}

\begin{proof}[Details for Remark~\textup{\ref{rem:surfaces}}]
Let $(M, g)$ be a closed Anosov surface with area $a$ and Euler characteristic $\chi(M) < 0$. Propositions~\ref{prop:trans} and~\ref{prop:conormal}(1) hold for $n = 2$ with the same proofs. By the first, $E^u$ is the graph of a continuous function $u$ on $\Sigma$ that solves the Riccati equation $Xu + u^2 + K = 0$ along the flow, where $K$ is the curvature. The functions $J$ and $u$ differ by the flow derivative of a continuous function, so the second gives $h_{m_L}(\phi_1) = \int u\,dm_L$. We integrate the Riccati equation and use the Gauss--Bonnet theorem:
\[
  h_{m_L}(\phi_1)^2 \le \int_\Sigma u^2\,dm_L = -\int_\Sigma K\,dm_L = -\frac{2\pi\chi(M)}{a}.
\]
On the other hand, $h_{\mathrm{top}}(\phi_1)^2 \ge -2\pi\chi(M)/a$ for every metric on $M$, and the inequality is strict unless the curvature is constant~\cite[Theorem~3.1]{Kat82}. If the two entropies agree, then $(M, g)$ has constant negative curvature.
\end{proof}

\section{The isometry as a barycenter map}\label{app:visual}

In this appendix we construct the isometry of Theorem~\ref{thm:riem} directly from the conjugacy $\Psi$, by the barycenter method of~\cite{BCG95}. Since $\Psi$ transports the Busemann functions of the symmetric space to $\widetilde{M}$, no Patterson--Sullivan measures are needed. The construction proves again that $(M, g)$ is locally symmetric, and it proves~\eqref{eq:exact-marking} without Mostow's theorem. We postpone the proofs of four facts to the end of the appendix.

\begin{proof}[Second proof of local symmetry and of~\eqref{eq:exact-marking}]
Let $\Psi : S_g^* M \to S_{g_0}^* M_0$ be a strict contact conjugacy as in Theorem~\ref{thm:finsler-rigidity}, where $(M_0, g_0)$ is a closed negatively curved rank-one locally symmetric manifold. By that theorem $\Vol(M, g) = \Vol(M_0, g_0)$.

We multiply $g$ and $g_0$ by the same constant, so that the universal cover $(Y, g_0)$ of $(M_0, g_0)$ has maximal sectional curvature $-1$. If $Y = \HH^1$, we regard it as $\HR^4$. After the corresponding dilation of the fibers, $\Psi$ is still a strict contact conjugacy, and the two volumes are still equal. Let $d \in \{1, 2, 4, 8\}$ be the real dimension of the underlying division algebra ($\R, \mathbb{C}, \mathbb{H}, \mathbb{O}$). Then the positive horosphere principal curvatures in $Y$ are $1$ with multiplicity $n - d$ and $2$ with multiplicity $d - 1$, and the volume entropy of $(Y, g_0)$ is $h_0 = n + d - 2$. The determinant estimate in Case~2 below needs $d / h_0 \le 1/2$. This holds for every non-Cayley rank-one space of dimension $n \ge 3$: indeed $1/(n-1) \le 1/2$ for $n \ge 3$, $2/(2m) \le 1/2$ for $m \ge 2$, and $4/(4m+2) \le 2/5$ for $m \ge 2$.

As in Section~\ref{sec:endpoints}, let $Z$ be the universal cover of $M$, with the lifted metric $g$ and deck group $\Gamma = \pi_1(M)$, and let $\rho : \Gamma \xrightarrow{\sim} \Gamma_0 = \pi_1(M_0)$ be the isomorphism induced by $\Psi$. Lift $\Psi$ to a $\rho$-equivariant strict-contact $C^\infty$ conjugacy $\widetilde{\Psi} : S_g^* Z \to S_{g_0}^* Y$ with $\widetilde{\Psi}^*\alpha_Y = \alpha_Z$. Because $\widetilde{\Psi}$ maps weak stable leaves to weak stable leaves, it induces a $\rho$-equivariant boundary homeomorphism $\eta \mapsto \xi(\eta)$ from $S_o = S_{g, o}^* Z$ onto $\partial_\infty Y$. Fix $o' \in Y$, let $B_\xi : Y \to \R$ be the target Busemann function normalized by $B_\xi(o') = 0$, and for $\xi = \xi(\eta) \in \partial_\infty Y$ and $x \in Z$ set
\begin{equation}\label{eq:Lxi}
  L_\xi(x) := B_\xi\bigl(\pi_Y \widetilde{\Psi}(N_\eta(x))\bigr).
\end{equation}
On the source graph we have $N_\eta^*\alpha_Z = -db_\eta$, on the target leaf we have $\pi_Y^*(-dB_\xi) = \alpha_Y$, and $\widetilde{\Psi}^*\alpha_Y = \alpha_Z$. Hence
\begin{equation}\label{eq:dLxi}
  dL_\xi(x) = db_\eta(x) \qquad \text{for all } x \in Z \text{ and } \xi = \xi(\eta) \in \partial_\infty Y.
\end{equation}
So $L_\xi - b_\eta$ is the constant $L_\xi(o)$, which is bounded and continuous in $\xi$. By Proposition~\ref{prop:busemann}(1), the derivatives of $L_\xi$ of each order are bounded uniformly in $\xi$.

Let $\nu_y$ ($y \in Y$) be the isotropic visual probability measure on $\partial_\infty Y$ seen from $y$. It satisfies the well-known identity
\begin{equation}\label{eq:vis-conf}
  d\nu_y(\xi) = e^{-h_0 B_\xi(y)}\,d\nu_{o'}(\xi).
\end{equation}
The proof is given below.

For each $x \in Z$, define a finite positive Borel measure $\sigma_x$ on $\partial_\infty Y$ with continuous strictly positive density by
\begin{equation}\label{eq:sigmax}
  d\sigma_x(\xi) := e^{-h_0 L_\xi(x)}\,d\nu_{o'}(\xi).
\end{equation}
These measures are equivariant: $\rho(\gamma)_*\sigma_x = \sigma_{\gamma x}$ for every $\gamma \in \Gamma$, as we show below.

Define the barycenter map $P : Z \to Y$ by letting $P(x)$ be the unique minimizer of the strictly convex function
\begin{equation}\label{eq:bary-fn}
  \mathcal{B}_x(y) := \int_{\partial_\infty Y} B_\xi(y)\,d\sigma_x(\xi) \qquad (y \in Y).
\end{equation}
Each $\Hess B_\xi(y)$ is positive semidefinite with a $1$-dimensional radial kernel, and $\sigma_x$ has full support; hence $\Hess\mathcal{B}_x(y) > 0$ everywhere. Moreover, $\mathcal{B}_x$ is proper, as we also show below. Thus the minimizer $P(x)$ exists, is unique, is $C^\infty$ by the implicit function theorem, and is $\rho$-equivariant. It therefore descends to a smooth map $P : M \to M_0$ inducing $\rho : \pi_1(M) \xrightarrow{\sim} \pi_1(M_0)$. Because $M$ and $M_0$ are closed aspherical manifolds, $P$ is a homotopy equivalence. The fundamental group of a closed aspherical manifold determines whether the manifold is orientable. So if $M$ is orientable, then $M_0$ is orientable as well, and $P$ has degree $\pm 1$. Otherwise each of the two manifolds has exactly one orientable connected double cover, and $\rho$ matches these covers. The lift $\widehat{P} : \widehat{M} \to \widehat{M}_0$ then has degree $\pm 1$, and the two covers have equal volume.

Fix $x \in Z$ and let $\mathbb{E}[\cdot]$ denote expectation under the normalized probability $\bar{\sigma}_x = \sigma_x / \sigma_x(\partial_\infty Y)$. Identifying $T_x Z$ and $T_{P(x)} Y$ with $\R^n$ via orthonormal bases, set $a = db_\eta(x)$ and $b = dB_\xi(P(x))$ (both unit vectors), and define
\begin{equation}\label{eq:AHCK}
  A := \mathbb{E}[a a^T], \qquad H := \mathbb{E}[b b^T], \qquad C := \mathbb{E}[b a^T], \qquad K := \mathbb{E}\bigl[\Hess B_\xi(P(x))\bigr].
\end{equation}
Here $A, H, K$ are symmetric positive definite (by full support of $\bar{\sigma}_x$, with $\tr A = \tr H = 1$). Since $P(x)$ is the minimizer, $\int_{\partial_\infty Y} dB_\xi(P(x))\,e^{-h_0 L_\xi(x)}\,d\nu_{o'}(\xi) = 0$. We differentiate this identity in $x$ and use~\eqref{eq:dLxi}. The result is
\begin{equation}\label{eq:KDP}
  K\,DP_x = h_0\,C.
\end{equation}
For unit vectors $u, v \in \R^n$ we have $\langle H^{-1/2} C A^{-1/2} v, u\rangle = \mathbb{E}[\langle H^{-1/2} u, b\rangle\langle A^{-1/2} v, a\rangle]$, and by the Cauchy--Schwarz inequality this is at most $1$ in absolute value. So $H^{-1/2} C A^{-1/2}$ is a contraction. Its determinant is at most $1$ in absolute value, with equality only if it is orthogonal. Since $\tr A = 1$, the inequality between the arithmetic and geometric means gives $\det A \le n^{-n}$, with equality only if $A = \tfrac{1}{n} I$. Hence
\begin{equation}\label{eq:jac-bound}
  \lvert \Jac P(x) \rvert = \frac{h_0^n |\det C|}{\det K} \le \frac{h_0^n \sqrt{\det H \det A}}{\det K} \le \left(\frac{h_0}{\sqrt{n}}\right)^n \frac{\sqrt{\det H}}{\det K} \le 1.
\end{equation}
It remains to prove the last inequality in~\eqref{eq:jac-bound}, that is, $\det K \ge (h_0 / \sqrt{n})^n \sqrt{\det H}$. We do this in two cases, and we show that equality holds only if $H = \tfrac{1}{n} I$ and $K = \tfrac{h_0}{n} I$.
\begin{itemize}
  \item \emph{Case 1: Cayley hyperbolic plane $Y = \HO^2$ ($n = 16$, $d = 8$, $h_0 = 22$).} Since $\bar{\sigma}_x$ lies in the Lebesgue class of $\nu_{o'}$, Ruan~\cite[Proposition~4.1~(10), and Corollary~4.9~(52)]{Rua24} proves $(22/4)^{16}\sqrt{\det H}/\det K \le 1$ with equality iff $H = \tfrac{1}{16} I$. Suppose that equality holds. Then $\det K = (22/4)^{16}\sqrt{\det H} = (h_0/16)^{16}$. Each $\Hess B_\xi$ has trace $(n - d) + 2(d - 1) = h_0$, so $\tr K = h_0$, and the inequality between the arithmetic and geometric means gives $K = \tfrac{h_0}{16} I$.
  \item \emph{Case 2: $\HR^n$, $\HC^m$, and $\HH^m$ ($d \in \{1, 2, 4\}$, $n \ge 3$, $d/h_0 \le 1/2$).} In an orthonormal frame at $P(x)$, the stable Jacobi equation gives $K = I - H + \sum_{i=1}^{d-1} J_i H J_i^T$ for $d - 1$ orthogonal complex structures $J_i \in O(n)$ (compare~\cite[Section~4.1, (7)--(8)]{Rua24}). We first note that
  \begin{equation}\label{eq:simplex-det}
    \det\!\left(\frac{I - H}{n - 1}\right) \ge n^{-n}\bigl(n^n \det H\bigr)^{1/(n-1)}
  \end{equation}
  with equality iff $H = \tfrac{1}{n} I$. This is an elementary inequality for the eigenvalues of $H$, which we prove below. Next apply concavity of $\log\det$ to the convex combination $K / h_0 = \frac{n-1}{h_0}\frac{I-H}{n-1} + \sum_{i=1}^{d-1} \frac{1}{h_0}(J_i H J_i^T)$, noting that $\det(J_i H J_i^T) = \det H$ and $h_0 - (n - 2) = d$. We obtain
  \[
    \det\!\left(\frac{K}{h_0}\right) \ge \left(\det\frac{I - H}{n - 1}\right)^{\frac{n-1}{h_0}} (\det H)^{\frac{d-1}{h_0}} \ge n^{-n}\bigl(n^n \det H\bigr)^{\frac{d}{h_0}} \ge n^{-n}\bigl(n^n \det H\bigr)^{\frac{1}{2}} = n^{-\frac{n}{2}}\sqrt{\det H},
  \]
  using $0 < n^n \det H \le 1$ and $d/h_0 \le 1/2$. Equality forces equality in~\eqref{eq:simplex-det}, hence $H = \tfrac{1}{n} I$ and $K = \tfrac{h_0}{n} I$.
\end{itemize}

We integrate~\eqref{eq:jac-bound} over $M$ (or its orientation double cover $\widehat{M}$) and obtain
\[
  \Vol(M_0, g_0) = \left|\int_M P^*\,d\mathrm{vol}_{g_0}\right| \le \int_M |\Jac P|\,d\mathrm{vol}_g \le \Vol(M, g) = \Vol(M_0, g_0),
\]
where the first equality holds because $P$ has degree $\pm 1$.
By continuity, $|\Jac P(x)| = 1$ everywhere on $M$, so equality holds in every inequality of~\eqref{eq:jac-bound}. At every $x \in Z$ this forces $A = H = \tfrac{1}{n} I$, $K = \tfrac{h_0}{n} I$, and $DP_x = h_0 K^{-1} C = n C = H^{-1/2} C A^{-1/2} \in O(n)$. Hence $P : (M, g) \to (M_0, g_0)$ is a local isometry between closed manifolds, and so it is a covering map. It induces an isomorphism of fundamental groups, so it has one sheet and is an isometry. This shows again that $(M, g)$ is isometric to $(M_0, g_0)$.

It remains to prove~\eqref{eq:exact-marking}. With these values of $A$, $H$, $C$, and $DP_x$ we have $\mathbb{E}[\|b - DP_x a\|^2] = \tr H - 2\tr(DP_x^T C) + \tr(DP_x^T DP_x A) = 1 - \tfrac{2}{n}\tr(I) + 1 = 0$ at every $x \in Z$. Therefore $dB_\xi(P(x)) = (DP_x^{-1})^*(db_\eta(x))$ holds for $\bar{\sigma}_x$-almost every $\xi = \xi(\eta)$, and by continuity and full support for every $\eta \in S_o$. For any $v \in S_g^* Z$, it follows that $\widetilde{\Psi}(v)$ and $P_\#(v) = (P(\pi v), (DP_{\pi v}^{-1})^* v)$ have the same future endpoint in $\partial_\infty Y$. Along $\phi_t^Z v$, equivariance and compactness of $M$ keep $\pi_Y(\widetilde{\Psi}(\phi_t^Z v))$ and $P(\pi_Z(\phi_t^Z v))$ at uniformly bounded distance in $Y$ as $t \to -\infty$. Integrating~\eqref{eq:polar-exp} along the joining segments and applying Proposition~\ref{prop:vis}(2) shows that their past endpoints also agree. Since geodesics in negatively curved $Y$ are determined by their endpoints up to time shift, $\widetilde{\Psi}(v) = \phi_{\tau(v)}^Y(P_\#(v))$ for a continuous function $\tau : S_g^* Z \to \R$. By equivariance, $\tau$ descends to $S_g^* M$. It is invariant under the flow, because $\widetilde{\Psi}$ and $P_\#$ both commute with the flows. Since $\phi_t$ is topologically transitive (Lemma~\ref{lem:prelim}(2)), $\tau$ is a constant $\tau_0$. This proves~\eqref{eq:exact-marking}.
\end{proof}

It remains to prove the four facts that we used.

\begin{proof}[Proof of~\eqref{eq:vis-conf}]
On $S^* Y$, identify the normal quotient $T(S^* Y) / (E^s \oplus \R X_Y)$ with $E^u$ and give it the $\Isom(Y)$-invariant volume density. This density vanishes on vectors tangent to the weak stable leaf, so it restricts to a volume density on every transversal to the weak stable foliation. Since the unstable Jacobi eigenvalues are constant ($1$ with multiplicity $n - d$ and $2$ with multiplicity $d - 1$), pullback by $\phi_t^Y$ scales the density by $e^{h_0 t}$. Isotropy transitivity on each fiber $S_y^* Y$ implies that it restricts on every fiber to the same constant multiple of $\nu_y$. Furthermore, holonomy between local transversals at points $w_1, w_2$ on the same strong stable leaf has Jacobian $1$. To see this, conjugate the normal-quotient holonomy by $\phi_t^Y$: both domain and target densities scale by $e^{h_0 t}$, so the Jacobian is unchanged, while the distance between $\phi_t^Y(w_1)$ and $\phi_t^Y(w_2)$ tends to zero. In uniform homogeneous transverse coordinates the Jacobian therefore converges to $1$ as $t \to \infty$, so it equals $1$. Moving along a weak stable leaf from $S_{o'}^* Y$ to $S_y^* Y$ combines flow for time $-B_\xi(y)$ (scaling by $e^{-h_0 B_\xi(y)}$) with unit-Jacobian strong stable holonomy, which yields~\eqref{eq:vis-conf}.
\end{proof}

\begin{proof}[Equivariance of $\sigma_x$]
Let $\gamma \in \Gamma$. Putting $\gamma_0 = \rho(\gamma)$ and $\xi' = \gamma_0\xi$ (with $\eta' = \gamma\eta$), the Busemann cocycle identity on $Y$ gives $B_{\gamma_0^{-1}\xi'}(y) = B_{\xi'}(\gamma_0 y) - B_{\xi'}(\gamma_0 o')$, so $\rho$-equivariance of $\widetilde{\Psi}$ gives $L_{\gamma_0^{-1}\xi'}(x) + B_{\xi'}(\gamma_0 o') = L_{\xi'}(\gamma x)$. Meanwhile,~\eqref{eq:vis-conf} gives $d((\gamma_0)_*\nu_{o'})(\xi') = d\nu_{\gamma_0 o'}(\xi') = e^{-h_0 B_{\xi'}(\gamma_0 o')}\,d\nu_{o'}(\xi')$. Multiplying by $e^{-h_0 L_{\gamma_0^{-1}\xi'}(x)}$ gives $e^{-h_0 L_{\xi'}(\gamma x)}\,d\nu_{o'}(\xi') = d\sigma_{\gamma x}(\xi')$, which is the claim.
\end{proof}

\begin{proof}[Properness of $\mathcal{B}_x$]
Suppose $y_j \to \infty$ converges in the cone compactification to $\xi_0 \in \partial_\infty Y$. For every $\xi \neq \xi_0$, the geodesic rays from $y_j$ to $\xi$ enter a fixed compact ball around $o'$ (Proposition~\ref{prop:vis}(3) on $Y$), so $B_\xi(y_j) / d_Y(o', y_j) \to 1$. Since $\sigma_x(\{\xi_0\}) = 0$ and $|B_\xi(y_j)| \le d_Y(o', y_j)$, dominated convergence yields $\mathcal{B}_x(y_j) / d_Y(o', y_j) \to \sigma_x(\partial_\infty Y) > 0$, so $\mathcal{B}_x$ is proper.
\end{proof}

\begin{proof}[Proof of~\eqref{eq:simplex-det}]
Let $\lambda_1, \dots, \lambda_n > 0$ ($\sum \lambda_i = 1$) be the eigenvalues of $H$, and put $F(\lambda) = \sum_{i=1}^n f(\lambda_i)$ with $f(t) = \log(1 - t) - \tfrac{1}{n-1}\log t$. On the compact simplex $\{\lambda_i \ge \varepsilon,\; \sum \lambda_i = 1\}$ ($0 < \varepsilon < \min_i \lambda_i$), let $x = \max_i \lambda_i$ and $y = \min_i \lambda_i$. If $x > y$, then $(n - 1) y \le 1 - x$, and a computation gives
  \[
    f'(x) - f'(y) = \frac{(x - y)\bigl(1 - x - y - (n - 2) x y\bigr)}{(n - 1) x y (1 - x)(1 - y)} \ge \frac{(x - y)(n - 2)(1 - x)^2}{(n - 1)^2 x y (1 - x)(1 - y)} > 0
  \]
  because $n \ge 3$. Moving a small amount of mass from $x$ to $y$ strictly decreases $F(\lambda)$. The unique minimizer is therefore $\lambda_1 = \dots = \lambda_n = 1/n$, which proves~\eqref{eq:simplex-det} along with its equality condition.
\end{proof}

\Needspace*{12\baselineskip}
\section{Proofs for Section~\ref{sec:thermo}}\label{app:thermo}

The notation is that of Sections~\ref{sec:prelim}, \ref{sec:endpoints}, and~\ref{sec:thermo}.

\begin{figure}[t]
  \centering
  \includegraphics[width=0.92\textwidth]{figs/fig4_pressure.pdf}
  \caption{The two cases of Theorem~\ref{thm:weighted}, drawn schematically. \textbf{(a)}~If the flow is rigid, then $P(q) = (1 - q)h$. Otherwise $P$ is strictly convex, and its tangent at $q = 1$ (dotted) meets the vertical axis at $h_{m_L} < h_{\mathrm{top}} = P(0)$. \textbf{(b)}~If the flow is rigid, then $A(\gamma) = c_\psi \ell(\gamma)$ for every closed orbit. Otherwise the plotted quantity has a normal limit law, so the mass of every interval of length $o(\sqrt{T})$ in $A(\gamma)$ tends to $0$.}
  \label{fig:pressure}
\end{figure}

\begin{proof}[Proof of Proposition~\ref{prop:volume}]
Fix a smooth positive volume $\Vol$ on $M$ lifted to $Z$, and an auxiliary lifted Riemannian metric on $S$. Choose $\varepsilon > 0$ smaller than half the covering injectivity radius of $S \to \Sigma$. For each $T > 0$, let $E_T \subset \Sigma$ be a minimal $(T, \varepsilon)$-spanning set of cardinality $N_{\mathrm{span}}(T, \varepsilon)$. Every $x \in B_F(o, T) \setminus \{o\}$ is joined to $o$ by a unique unit-speed minimizing ray $\pi(\phi_t v)$ ($v \in S_o$, $t = d(o, x) \in (0, T]$). Picking $w \in E_T$ within $\varepsilon$ of the projection of $v$ in the time-$T$ Bowen metric, the unique lift $\tilde{w}$ of $w$ within $\varepsilon$ of $v$ stays within $\varepsilon$ of $\phi_s v$ for all $s \in [0, T]$. Each $w \in E_T$ has at most a uniform number $C_0$ of lifts within $\varepsilon$ of $S_o$, and $B_F(o, T)$ is covered by base balls of fixed radius $C_1$ centered at $\pi(\phi_k \tilde{w})$ ($k \in \{0, 1, \dots, \lfloor T\rfloor\} \cup \{T\}$). Hence $\Vol(B_F(o, T)) \le C_2 (T + 2) N_{\mathrm{span}}(T, \varepsilon)$, giving
\begin{equation}\label{eq:hvol-ub}
  \limsup_{T \to \infty} \frac{1}{T}\log\Vol\bigl(B_F(o, T)\bigr) \le h_{\mathrm{top}}(\phi_1).
\end{equation}

For the lower bound, consider unique minimizing unit-speed segments between $x, y \in Z$ at distance $r = d(x, y) \ge R_0$ ($R_0$ from Proposition~\ref{prop:vis}), and let $v(x, y) \in S_{F, x}^* Z$ be the initial covector from $x$ to $y$. We show that for every $\theta \in [0, 1]$, $(x, y) \mapsto \phi_{\theta r(x, y)} v(x, y)$ has uniformly bounded derivative independently of $r \ge R_0$ and $\theta \in [0, 1]$. Fixing $x$ and varying $y$ by $\delta y$ induces a vertical variation $w = D_y v(x, y)[\delta y] \in V_{v(x, y)} \cap TS$ obeying $|w| \le C e^{-a r}|\delta y|$ by~\eqref{eq:polar-exp} (at basepoint $x$), and $|\delta r| \le C|\delta y|$. Write $w = s + u \in E^s \oplus E^u$. At time $r$, $d\pi(D\phi_r u) + d\pi(D\phi_r s) + d\pi(X)\delta r = \delta y$, while $|D\phi_r s| \le C e^{-a r}|w| \le C|\delta y|$. By the uniform inverse bound on $d\pi|_{E^u \oplus \R X}$ (Proposition~\ref{prop:trans}), $|D\phi_r u| \le C|\delta y|$. Hence for every $\theta \in [0, 1]$,
\begin{equation}\label{eq:mid-deriv}
\begin{aligned}
  \bigl|D_y\bigl(\phi_{\theta r} v(x, y)\bigr)[\delta y]\bigr|
  &= \bigl|D\phi_{\theta r} s + D\phi_{(\theta - 1) r}(D\phi_r u) + \theta X\,\delta r\bigr| \\
  &\le C\bigl(e^{-a\theta r} + e^{-a(1 - \theta) r} + 1\bigr)|\delta y| \le 3C|\delta y|.
\end{aligned}
\end{equation}
Reversibility gives $\phi_{\theta r} v(x, y) = \iota\phi_{(1 - \theta) r} v(y, x)$. Applying~\eqref{eq:mid-deriv} at $1 - \theta$ therefore yields the same uniform bound when $x$ varies and $y$ is fixed. Now take nearby pairs $(x, y)$ and $(x', y')$ with $d(x, x') \le \delta$, $d(y, y') \le \delta$, and $r = d(x, y) \ge R_0 + 2\delta$. Joining $x$ to $x'$ and $y$ to $y'$ by minimizing segments of length at most $\delta$ and integrating~\eqref{eq:mid-deriv} gives $d_S(\phi_{\theta r} v(x, y), \phi_{\theta r'} v(x', y')) \le C_3\delta$ for every $\theta \in [0, 1]$. Moreover $|r - r'| \le 2\delta$ and $\|X\|$ is bounded on $\Sigma$. Whenever $r, r' \in [T - 2\delta, T + 2\delta]$ with $T \ge R_0 + 4\delta$, setting $\theta = \min(t/r, 1)$ gives $d_S(\phi_t v(x, y), \phi_t v(x', y')) \le C_4\delta$ for all $t \in [0, T]$.

Choose a compact fundamental domain $\mathcal{F} \subset Z$ containing $o$, and let $\mathcal{U}$ be any finite open cover of $\Sigma$ with Lebesgue number $2\varepsilon_0 > 0$. Pick $\delta > 0$ so that $2 C_4\delta < \varepsilon_0$. For each integer $m \ge R_0 + 4\delta$, choose maximal $\delta$-separated nets $\mathcal{N}_0 \subset \mathcal{F}$ and $\mathcal{N}_m \subset B_F(o, m + \diam\mathcal{F} + 1)$. Disjoint $\delta/2$-balls centered at $\mathcal{N}_m$ each have volume at least $c_\delta > 0$, so $|\mathcal{N}_0|\cdot|\mathcal{N}_m| \le C_\delta \Vol(B_F(o, m + C'))$. Assign each $v \in \Sigma$ (with $\pi(v)$ lifted into $\mathcal{F}$) to a nearest pair $(x_0, y_0) \in \mathcal{N}_0 \times \mathcal{N}_m$ to $(\pi(v), \pi(\phi_m v))$. Any two vectors $v, v'$ in the same bin satisfy $d(\pi v, \pi v') \le 2\delta$ and $d(\pi\phi_m v, \pi\phi_m v') \le 2\delta$, so $d_S(\phi_k v, \phi_k v') \le 2 C_4\delta < \varepsilon_0$ for all $k \in \{0, 1, \dots, m\}$. Every bin thus lies inside a single set of $\bigvee_{k=0}^m \phi_{-k}\mathcal{U}$, giving $N(\bigvee_{k=0}^m \phi_{-k}\mathcal{U}) \le C_\delta \Vol(B_F(o, m + C'))$. Taking logarithms, dividing by $m$, passing along a $\liminf$ subsequence, and taking the supremum over finite covers $\mathcal{U}$ yields
\begin{equation}\label{eq:hvol-lb}
  h_{\mathrm{top}}(\phi_1) \le \liminf_{T \to \infty} \frac{1}{T}\log\Vol\bigl(B_F(o, T)\bigr).
\end{equation}
The proposition follows from~\eqref{eq:hvol-ub} and~\eqref{eq:hvol-lb}.
\end{proof}

\subsection*{Weights and pressure}
We state a stronger form of Theorem~\ref{thm:thermo}, in which the closed geodesics carry weights. Let $J$ be the function of Proposition~\ref{prop:conormal}, so that $A(\gamma) = \int_\gamma J$ for every closed geodesic $\gamma$. For a real H\"older function $\psi : \Sigma \to \R$, let $P_{\mathrm{flow}}(\psi)$ be its topological pressure and $\nu_\psi$ its equilibrium state, and put $c_\psi = \nu_\psi(J)$. For $q \in \R$ put $P(q) = P_{\mathrm{flow}}(-qJ)$ and $\mu_q = \nu_{-qJ}$. Let $\mu_{T, \Delta, \psi}^*$ be the probability measure on $\mathcal{P}^*(T, \Delta)$ that gives $\gamma$ a weight proportional to $\exp(\int_\gamma \psi)$. For $\psi = 0$ this is $\mu_{T, \Delta}^*$.

\begin{theorem}[Pressure and weighted closed geodesics]\label{thm:weighted}
Let $(M, F)$ be as in Theorem~\textup{\ref{thm:thermo}}.
\begin{enumerate}
  \item We have $m_L = \mu_1$ and $P(1) = 0$, and $P$ is real-analytic on $\R$.
  \item Conditions \textup{(i)}--\textup{(v)} of Theorem~\textup{\ref{thm:thermo}} are also equivalent to each of the following.
  \begin{enumerate}[label=(\roman*),start=6]
    \item $\mu_{q_1} = \mu_{q_2}$ for some $q_1 \neq q_2$; equivalently, $P$ is affine on some nontrivial interval; equivalently, $P''(q_0) = 0$ for some $q_0$.
    \item There are a real H\"older function $\psi$, a number $\Delta > 0$, and sequences $T_k \to \infty$, $a_k \in \R$, and $r_k \ge 0$ with $r_k / \sqrt{T_k} \to 0$, such that
    \begin{equation}\label{eq:subdiff-pos}
      \limsup_{k \to \infty} \mu_{T_k, \Delta, \psi}^*\bigl(\{\gamma \in \mathcal{P}^*(T_k, \Delta) : |A(\gamma) - a_k| \le r_k\}\bigr) > 0.
    \end{equation}
  \end{enumerate}
  \item Suppose that these conditions fail. Then $m_L$ and $\mu_{\mathrm{BM}}$ are mutually singular, and $P'' > 0$ on $\R$. Let $\psi$ be a real H\"older function. Then $\sigma_\psi^2 := \partial_t^2|_{t=0} P_{\mathrm{flow}}(\psi + tJ)$ is positive, and as $T \to \infty$ the following quantities converge in distribution to $\mathcal{N}(0, \sigma_\psi^2)$: the integral $T^{-1/2}\int_0^T (J \circ \phi_s - c_\psi)\,ds$ under $\nu_\psi$, and $T^{-1/2}(A(\gamma) - c_\psi\,\ell(\gamma))$ under $\mu_{T, \Delta, \psi}^*$ for every $\Delta > 0$. Moreover, \eqref{eq:subdiff-zero} holds with $\mu_{T, \Delta, \psi}^*$ in place of $\mu_{T, \Delta}^*$.
\end{enumerate}
\end{theorem}

The conditions remain equivalent if all closed orbits are used in place of prime ones, or closed windows $[T, T + \Delta]$ in place of half-open ones. Figure~\ref{fig:pressure} shows the two cases.

The proof rests on two propositions. The first is a form of the central limit theorem for hyperbolic flows. Put $p_\psi(t) = P_{\mathrm{flow}}(\psi + tJ)$.

\begin{proposition}\label{prop:pressure}
Let $\psi$ be a real H\"older function. Then $p_\psi$ is real-analytic on $\R$, and $p_\psi'(0) = c_\psi$. We have $p_\psi''(0) = 0$ if and only if there is a constant $c$ with $A(\gamma) = c\,\ell(\gamma)$ for every closed geodesic $\gamma$. If $p_\psi''(0) > 0$, then $T^{-1/2}\int_0^T (J \circ \phi_s - c_\psi)\,ds$ converges in distribution under $\nu_\psi$ to $\mathcal{N}(0, p_\psi''(0))$ as $T \to \infty$.
\end{proposition}

The second is the corresponding statement for closed orbits. For $\psi = 0$ it is due to Cantrell and Sharp~\cite{CS21}, and for positive pressure to Dilsavor and Marshall Reber~\cite{DMR23}.

\begin{proposition}\label{prop:orbits}
Suppose that $A(\gamma)$ is not a constant multiple of $\ell(\gamma)$. Let $\psi$ be a real H\"older function, let $\Delta > 0$, and put $\sigma_\psi^2 = p_\psi''(0) > 0$. Then $T^{-1/2}(A(\gamma) - c_\psi \ell(\gamma))$ converges in distribution under $\mu_{T, \Delta, \psi}^*$ to $\mathcal{N}(0, \sigma_\psi^2)$ as $T \to \infty$. The same holds if all closed orbits are used in place of prime ones, or closed windows $[T, T + \Delta]$ in place of half-open ones.
\end{proposition}

\begin{proof}[Proof of Theorem~\textup{\ref{thm:weighted}(1)} and~\textup{(3)}]
Proposition~\ref{prop:conormal}(1) gives $m_L = \mu_1$ and $P(1) = 0$, and Proposition~\ref{prop:pressure} with $\psi = 0$ shows that $P$ is real-analytic. This is~(1). Now suppose that~(iv) fails. By Theorem~\ref{thm:thermo}(2), conditions (i)--(v) then all fail. We use only this, so the proof of~(2) below may use the result. The measures $m_L$ and $\mu_{\mathrm{BM}}$ are distinct ergodic measures, so they are mutually singular. By Proposition~\ref{prop:pressure}, $P''(q) > 0$ for all $q \in \R$. Propositions~\ref{prop:pressure} and~\ref{prop:orbits} give the two limit laws. The last statement follows from the second limit law by the argument on small intervals in Section~\ref{sec:thermo}, with $c_\psi$ and $\sigma_\psi$ in place of $c$ and $\sigma$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:pressure}]
This is a standard form of the central limit theorem for hyperbolic flows; see Ratner~\cite{Rat73} and Denker and Philipp~\cite{DP84}. We derive it from the results in~\cite{PP90}, because we also need the formula for the variance.

We first pass to a symbolic model. By~\cite[Theorem~6.4.5]{FH19} and~\cite[Appendix~III, (III.8)]{PP90}, $\phi_t$ is coded by a suspension flow over a transitive subshift of finite type, with a H\"older roof function $r$ that is bounded below by a positive constant. If the shift has a period $d > 1$, we replace it by its $d$-th power on one cyclic component, with the roof function $\sum_{j=0}^{d-1} r \circ \sigma^j$. So we may assume that the two-sided shift $(\Sigma_0, \sigma)$ is topologically mixing. The map from the suspension to $\Sigma$ is H\"older continuous and bounded-to-one. It preserves entropy, and every flow-invariant probability measure on $\Sigma$ has an invariant lift. Hence the pressure of a function on $\Sigma$ is the pressure of its lift. Let $U$ and $V$ be the integrals of $\psi$ and $J$ over the roof. They are H\"older functions on $\Sigma_0$.

Some results in~\cite{PP90} are stated for one-sided shifts. By~\cite[Proposition~1.2]{PP90}, each of the functions $U$, $V$, and $r$ is cohomologous to a H\"older function that depends only on the future coordinates. This changes the Birkhoff sums $S_k$ only by a bounded amount. So it does not change pressures, equilibrium states, variances, and limit laws, and it changes exponential moments at most by a constant factor. We use this below without further comment. The roof of the suspension stays $r$.

Write $p = p_\psi$, and let $m_t$ be the unique shift equilibrium state of $U + tV - p(t)r$ (with $m = m_0$), whose suspension projects to $\nu_{\psi + tJ}$. By~\cite[Proposition~6.1, and Propositions~4.7--4.8, 4.10--4.12]{PP90}, $p(t)$ satisfies the real-analytic implicit equation
\begin{equation}\label{eq:press-imp}
  P_{\mathrm{shift}}\bigl(U + tV - p(t) r\bigr) = 0,
\end{equation}
whose $p$-derivative at every $t \in \R$ is $-m_t(r) < 0$. Hence $p(t)$ is real-analytic on $\R$, with
\begin{equation}\label{eq:press-deriv}
  p'(0) = \frac{m(V)}{m(r)} = \nu_\psi(J) =: c_\psi, \qquad p''(0) = \frac{\sigma_{\mathrm{shift}}^2(G)}{m(r)}, \qquad G := V - c_\psi r.
\end{equation}
By~\cite[Proposition~4.12]{PP90}, $\sigma_{\mathrm{shift}}^2(G) = 0$ iff $G$ is a shift coboundary on $\Sigma_0$. When $G$ is a shift coboundary, every periodic flow orbit $\gamma$ lifts to a periodic shift orbit after finitely many traversals (its period permutes a nonempty finite fiber), forcing $A(\gamma) = c_\psi \ell(\gamma)$ for every closed geodesic $\gamma$. Conversely, if $A(\gamma) = c\,\ell(\gamma)$ for all $\gamma$, Liv\v{s}ic~\cite[Theorem~7.2.1]{FH19} yields $J = c + Xf$, so $p(t) = P_{\mathrm{flow}}(\psi) + c t$ and $p''(0) = 0$.

Now assume $p''(0) > 0$, so $\sigma_{\mathrm{shift}}^2(G) > 0$. Let $W \in \{G, r - m(r)\}$. We compare the Gibbs bounds on cylinders for the functions $U - p(0)r$ and $U - p(0)r + sW$. The leading eigenvalue of the transfer operator is simple and isolated, so it depends analytically on $s$~\cite[Chapters~2--4]{PP90}. Hence there are constants $C, s_0 > 0$ such that
\begin{equation}\label{eq:mgf}
  m\bigl(\exp(s S_j W)\bigr) \le C \exp(C j s^2) \qquad \text{for all } j \ge 1 \text{ and } |s| \le s_0,
\end{equation}
so $m(|S_j W| \ge u) \le C \exp(-c_1 \min(u^2/j, u))$ for every $u > 0$. Under the suspended probability $\widetilde{\nu}_\psi$ projecting onto $\nu_\psi$, a point $(x, u)$ with $0 \le u < r(x)$ has base $x$ distributed with bounded density $r / m(r)$ relative to $m$. Moreover, $\int_0^T (J \circ \phi_s - c_\psi)\,ds = S_{N_T} G + O(1)$, where $N_T := \max\{j \ge 0 : S_j r(x) \le T + u\}$. Set $k := \lfloor T / m(r)\rfloor$ and $j_\pm := k \pm \lceil T^{3/4}\rceil$. On the event $\{|N_T - k| > \lceil T^{3/4}\rceil\}$, either $S_{j_+} r \le T + \|r\|_\infty$ or $S_{j_-} r > T$. For large $T$, this forces $|S_{j_\pm}(r - m(r))| \ge \tfrac{1}{2} m(r) T^{3/4}$, an event of probability $O(\exp(-c_2\sqrt{T}))$ by~\eqref{eq:mgf}. On the complementary event $\{|N_T - k| \le \lceil T^{3/4}\rceil\}$, use $\sigma$-invariance of $m$,~\eqref{eq:mgf}, and a union bound over increments of length at most $\lceil T^{3/4}\rceil$ from $k$: the probability that $\max_{|j - k| \le \lceil T^{3/4}\rceil} |S_j G - S_k G| > T^{7/16}$ is at most $C T \exp(-c_3 T^{1/8})$. Applying the deterministic $O(T)$ bound on these exponentially rare events shows that $T^{-1/2}(S_{N_T} G - S_k G) \to 0$ in $L^2(\widetilde{\nu}_\psi)$.

By~\cite[Theorem~4.13]{PP90}, $k^{-1/2} S_k G \Rightarrow \mathcal{N}(0, \sigma_{\mathrm{shift}}^2(G))$ under $m$. Take any bounded Lipschitz test function $\Phi$. Shifting by a fixed integer changes $k^{-1/2} S_k G$ by $O(k^{-1/2})$, so we may replace $r / m(r)$ with its $L$-step backward Ces\`aro average $\tfrac{1}{L}\sum_{j=0}^{L-1} (r/m(r)) \circ \sigma^{-j}$ on the two-sided shift at error $O_L(k^{-1/2})$. By ergodicity, these averages converge to $1$ in $L^1(m)$, so $k^{-1/2} S_k G$ keeps the same Gaussian limit under $(r/m(r))\,dm$. Multiplying by $\sqrt{k/T} \to m(r)^{-1/2}$ yields $T^{-1/2}\int_0^T (J \circ \phi_s - c_\psi)\,ds \Rightarrow \mathcal{N}(0, p''(0))$ under $\nu_\psi$; uniform integrability from~\eqref{eq:mgf} gives second-moment convergence as well.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:orbits}]
By assumption and Liv\v{s}ic's theorem, $J$ is not cohomologous to a constant. Since $\ker\alpha = E^s \oplus E^u$ is contact, $E^s$ and $E^u$ are not jointly integrable, and by Proposition~\ref{prop:pressure} the centered observable $\varphi := J - c_\psi$ has $\sigma_\psi^2 = p''(0) > 0$.

\emph{Case A: $P_{\mathrm{flow}}(\psi) > 0$.} By Dilsavor--Marshall Reber~\cite[Theorem~3.4; proved in Section~4]{DMR23} (extending Cantrell--Sharp~\cite{CS21}), $T^{-1/2}(A(\gamma) - c_\psi \ell(\gamma))$ under $\mu_{T, \Delta, \psi}$ on $\mathcal{P}(T, \Delta)$ converges in distribution to $\mathcal{N}(0, \sigma_\psi^2)$. Here $\mathcal{P}(T, \Delta)$ is the set of all closed orbits with length in $(T, T + \Delta]$, and $\mu_{T, \Delta, \psi}$ is the corresponding probability measure. By~\cite[Lemma~3.2, and Proposition~4.2]{DMR23}, the total $\psi$-weight of non-prime orbits in $(T, T + \Delta]$ is exponentially negligible ($\mu_{T, \Delta, \psi}(\mathcal{P}(T, \Delta) \setminus \mathcal{P}^*(T, \Delta)) \to 0$ exponentially fast), so $\mu_{T, \Delta, \psi}^*$ has vanishing total-variation distance from $\mu_{T, \Delta, \psi}$ and shares the limit $\mathcal{N}(0, \sigma_\psi^2)$.

\emph{Case B: Constant-shift reduction for $P_{\mathrm{flow}}(\psi) \le 0$.} As in~\cite[p.~7]{DMR23}, pick $C > 0$ with $P_{\mathrm{flow}}(\psi + C) = P_{\mathrm{flow}}(\psi) + C > 0$. Adding $C$ preserves $\nu_\psi$, $c_\psi$, and $\sigma_\psi^2$. For any integer $k \ge 1$, split $(T, T + \Delta]$ into $k$ disjoint subwindows $I_i = (T_i, T_i + \Delta/k]$ with $T_i = T + (i - 1)\Delta/k$ ($1 \le i \le k$). By~\cite[Proposition~4.2]{DMR23} applied to $\psi + C$ on each width-$\Delta/k$ subwindow, every $\mathcal{P}^*(T_i, \Delta/k)$ is nonempty for large $T$. On each $I_i$, the unnormalized weights $\exp(\int_\gamma (\psi + C)) = e^{C\ell(\gamma)}\exp(\int_\gamma \psi)$ differ from $e^{C T_i}\exp(\int_\gamma \psi)$ by a factor in $(1, e^{C\Delta/k}]$, so the Radon--Nikodym ratio between $\mu_{T_i, \Delta/k, \psi}^*$ and $\mu_{T_i, \Delta/k, \psi+C}^*$ lies in $[e^{-C\Delta/k}, e^{C\Delta/k}]$. For any $x \in \R$, put $E_T(x) = \{\gamma : T^{-1/2}(A(\gamma) - c_\psi \ell(\gamma)) \le x\}$. Since $T_i / T \to 1$, Case~A for $\psi + C$ gives $\mu_{T_i, \Delta/k, \psi+C}^*(E_T(x)) \to \Phi(x/\sigma_\psi)$ where $\Phi$ is the standard normal distribution function. Because $\mu_{T, \Delta, \psi}^*(E_T(x))$ is a convex combination of the subwindow probabilities $\mu_{T_i, \Delta/k, \psi}^*(E_T(x))$,
\[
  e^{-C\Delta/k}\Phi(x/\sigma_\psi) \le \liminf_{T \to \infty}\mu_{T, \Delta, \psi}^*(E_T(x)) \le \limsup_{T \to \infty}\mu_{T, \Delta, \psi}^*(E_T(x)) \le e^{C\Delta/k}\Phi(x/\sigma_\psi).
\]
Letting $k \to \infty$ yields $\mu_{T, \Delta, \psi}^*(E_T(x)) \to \Phi(x/\sigma_\psi)$ for every $x \in \R$. On $(T, T + \Delta]$, the Radon--Nikodym ratio lies in $[e^{-C\Delta}, e^{C\Delta}]$, which transfers exponential negligibility of non-prime orbits from $\psi + C$ to $\psi$ and gives the same limit law on $\mathcal{P}(T, \Delta)$. For closed windows $[T, T + \Delta]$, compare $(T - \delta, T]$ against $(T, T + \Delta]$ via~\cite[Proposition~4.2]{DMR23} for $\psi + C$ (with $C = 0$ in Case~A) and let $\delta \downarrow 0$; the boundary mass at $\ell(\gamma) = T$ vanishes.
\end{proof}

\begin{proof}[Proof of Theorem~\textup{\ref{thm:weighted}(2)}]
We show that (vi) and (vii) are equivalent to~(iv). Suppose that~(iv) holds. By the proof in Section~\ref{sec:thermo}, $J = h + XU$ with $h = h_{\mathrm{top}}(\phi_1)$. So $P(q) = (1 - q)h$ is affine, and $\mu_q = m_L$ for every $q$. This gives all three forms of~(vi).

Conversely, each form of~(vi) implies~(iv). First, let $\mu_{q_1} = \mu_{q_2}$ with $q_1 \neq q_2$, and put $c = (P(q_1) - P(q_2))/(q_2 - q_1)$. We compare the Gibbs estimates of~\cite[Theorem~3.1]{Cli24} for the two potentials along $k$ repetitions of a periodic orbit $\gamma$. They show that $k(q_2 - q_1)(A(\gamma) - c\,\ell(\gamma))$ is bounded in $k$, so $A(\gamma) = c\,\ell(\gamma)$. Second, let $P$ be affine on $[q_1, q_2]$ with $q_1 < q_2$. The equilibrium state $\mu$ of the midpoint gives a line $q \mapsto h_\mu(\phi_1) - q\int J\,d\mu$ that lies below $P$ and touches it at the midpoint. Since $P$ is affine on $[q_1, q_2]$, the line agrees with $P$ there. So $\mu$ is an equilibrium state at both ends, and $\mu_{q_1} = \mu_{q_2}$. Third, let $P''(q_0) = 0$. Then Proposition~\ref{prop:pressure} with $\psi = -q_0 J$ gives~(iv).

(iv) $\implies$ (vii). By~\cite[Proposition~4.2]{DMR23} for the potential $0$, whose pressure $h$ is positive, $\mathcal{P}^*(T, \Delta)$ is nonempty for all large $T$. Every orbit in it satisfies $|A(\gamma) - hT| \le h\Delta$. So~\eqref{eq:subdiff-pos} holds for $\psi = 0$ and every $\Delta > 0$, with $T_k = k$ for all large $k$, $a_k = hk$, and $r_k = h\Delta$.

(vii) $\implies$ (iv). Suppose that~(iv) fails and that sequences as in~(vii) are given. We pass to a strictly increasing subsequence of $T_k$ along which the limit superior is attained. Put $r(T_k) = r_k$ along this subsequence and $r(T) = 0$ for all other $T$. Then $r(T) = o(\sqrt{T})$, and~\eqref{eq:subdiff-zero} for $\mu_{T, \Delta, \psi}^*$ shows that the limit superior is $0$, so (vii) fails.
\end{proof}

\FloatBarrier
\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author stands behind every result in this paper and assumes full responsibility for its correctness.

\begingroup\raggedright

\endgroup


\begin{thebibliography}{CGIP03}

\bibitem[AASS23]{AASS23}
A.~Abbondandolo, M.~R.~R.~Alves, M.~Sa\u{g}lam, and F.~Schlenk,
\emph{Entropy collapse versus entropy rigidity for Reeb and Finsler flows},
Selecta Math.\ (N.S.) \textbf{29} (2023), no.~5, Paper No.~67; arXiv:2103.01144v3 (2023).
\url{https://doi.org/10.1007/s00029-023-00865-8}

\bibitem[Bar17]{Bar17}
T.~Barthelm\'e,
\emph{On deformations of the spectrum of a Finsler--Laplacian that preserve the length spectrum},
Bull.\ Soc.\ Math.\ France \textbf{145} (2017), no.~3, 421--448.
\url{https://doi.org/10.24033/bsmf.2743}

\bibitem[BFL92]{BFL92}
Y.~Benoist, P.~Foulon, and F.~Labourie,
\emph{Flots d'Anosov \`a distributions stable et instable diff\'erentiables},
J.\ Amer.\ Math.\ Soc.\ \textbf{5} (1992), no.~1, 33--74.
\url{https://doi.org/10.1090/S0894-0347-1992-1124979-1}

\bibitem[BCG95]{BCG95}
G.~Besson, G.~Courtois, and S.~Gallot,
\emph{Entropies et rigidit\'es des espaces localement sym\'etriques de courbure strictement n\'egative},
Geom.\ Funct.\ Anal.\ \textbf{5} (1995), no.~5, 731--799.
\url{https://doi.org/10.1007/BF01897050}

\bibitem[BK14]{BK14}
G.~Bianchi and M.~Kelly,
\emph{The Blaschke--Santal\'o inequality},
arXiv:1312.0244v3 (2014); published as \emph{A Fourier analytic proof of the Blaschke--Santal\'o inequality}, Proc.\ Amer.\ Math.\ Soc.\ \textbf{143} (2015), no.~11, 4901--4912.
\url{https://doi.org/10.1090/proc/12785}

\bibitem[BM21]{BM21}
K.~Burns and V.~S.~Matveev,
\emph{Open problems and questions about geodesics},
Ergodic Theory Dynam.\ Systems \textbf{41} (2021), no.~3, 641--684.
\url{https://doi.org/10.1017/etds.2019.73}

\bibitem[CS21]{CS21}
S.~Cantrell and R.~Sharp,
\emph{A central limit theorem for periodic orbits of hyperbolic flows},
Dyn.\ Syst.\ \textbf{36} (2021), no.~1, 142--153.
\url{https://doi.org/10.1080/14689367.2020.1849030}

\bibitem[CEG23]{CEG23}
D.~Chen, A.~Erchenko, and A.~Gogolev,
\emph{Riemannian Anosov extension and applications},
J.\ \'Ec.\ polytech.\ Math.\ \textbf{10} (2023), 945--987.
\url{https://doi.org/10.5802/jep.237}

\bibitem[Cli24]{Cli24}
V.~Climenhaga,
\emph{SRB and equilibrium measures via dimension theory},
in \emph{A Vision for Dynamics in the 21st Century: The Legacy of Anatole Katok},
Cambridge Univ.\ Press, 2024, pp.~94--138; arXiv:2009.09260v2 (2021).
\url{https://arxiv.org/abs/2009.09260}

\bibitem[CGIP03]{CGIP03}
G.~Contreras, J.-M.~Gambaudo, R.~Iturriaga, and G.~P.~Paternain,
\emph{The asymptotic Maslov index and its applications},
Ergodic Theory Dynam.\ Systems \textbf{23} (2003), no.~5, 1415--1443.
\url{https://doi.org/10.1017/S0143385703000063}

\bibitem[DP84]{DP84}
M.~Denker and W.~Philipp,
\emph{Approximation by Brownian motion for Gibbs measures and flows under a function},
Ergodic Theory Dynam.\ Systems \textbf{4} (1984), no.~4, 541--552.
\url{https://doi.org/10.1017/S0143385700002637}

\bibitem[DLVY20]{DLVY20}
J.~De~Simoi, M.~Leguil, K.~Vinhage, and Y.~Yang,
\emph{Entropy rigidity for 3D conservative Anosov flows and dispersing billiards},
Geom.\ Funct.\ Anal.\ \textbf{30} (2020), no.~5, 1337--1369.
\url{https://doi.org/10.1007/s00039-020-00547-z}

\bibitem[DMR23]{DMR23}
C.~Dilsavor and J.~Marshall Reber,
\emph{A positive proportion Livshits theorem},
Proc.\ Amer.\ Math.\ Soc.\ \textbf{152} (2024), no.~11, 4729--4744; arXiv:2304.01372v2 (2023).
\url{https://doi.org/10.1090/proc/16880}

\bibitem[Dur98]{Dur98}
C.~E.~Dur\'an,
\emph{A volume comparison theorem for Finsler manifolds},
Proc.\ Amer.\ Math.\ Soc.\ \textbf{126} (1998), no.~10, 3079--3082.
\url{https://doi.org/10.1090/S0002-9939-98-04629-2}

\bibitem[Ebe72]{Ebe72}
P.~Eberlein,
\emph{Geodesic flow in certain manifolds without conjugate points},
Trans.\ Amer.\ Math.\ Soc.\ \textbf{167} (1972), 151--170.
\url{https://doi.org/10.1090/S0002-9947-1972-0295387-4}

\bibitem[Ebe73]{Ebe73}
P.~Eberlein,
\emph{When is a geodesic flow of Anosov type? I, II},
J.\ Differential Geom.\ \textbf{8} (1973), no.~3, 437--463 and no.~4, 565--577.
Part~I: \url{https://doi.org/10.4310/jdg/1214431801} and
Part~II: \url{https://doi.org/10.4310/jdg/1214431959}

\bibitem[Egl97]{Egl97}
D.~Egloff,
\emph{On the dynamics of uniform Finsler manifolds of negative flag curvature},
Ann.\ Global Anal.\ Geom.\ \textbf{15} (1997), no.~2, 101--116.
\url{https://doi.org/10.1023/A:1006576822477}

\bibitem[FH19]{FH19}
T.~Fisher and B.~Hasselblatt,
\emph{Hyperbolic Flows},
Zurich Lectures in Advanced Mathematics, European Mathematical Society, 2019.
\url{https://doi.org/10.4171/200}

\bibitem[Fla95]{Fla95}
L.~Flaminio,
\emph{Local entropy rigidity for hyperbolic manifolds},
Comm.\ Anal.\ Geom.\ \textbf{3} (1995), no.~4, 555--596.
\url{https://doi.org/10.4310/CAG.1995.v3.n4.a2}

\bibitem[Fou01]{Fou01}
P.~Foulon,
\emph{Entropy rigidity of Anosov flows in dimension three},
Ergodic Theory Dynam.\ Systems \textbf{21} (2001), no.~4, 1101--1112.
\url{https://doi.org/10.1017/S0143385701001523}

\bibitem[FM82]{FM82}
A.~Freire and R.~Ma\~n\'e,
\emph{On the entropy of the geodesic flow in manifolds without conjugate points},
Invent.\ Math.\ \textbf{69} (1982), no.~3, 375--392.
\url{https://doi.org/10.1007/BF01389360}

\bibitem[Gul75]{Gul75}
R.~Gulliver,
\emph{On the variety of manifolds without conjugate points},
Trans.\ Amer.\ Math.\ Soc.\ \textbf{210} (1975), 185--201.
\url{https://doi.org/10.1090/S0002-9947-1975-0383294-0}

\bibitem[Hum26]{Hum26}
T.~Humbert,
\emph{Katok's entropy conjecture near real and complex hyperbolic metrics},
Duke Math.\ J.\ \textbf{175} (2026), no.~1, 135--184; arXiv:2409.11197v3 (2025).
\url{https://doi.org/10.1215/00127094-2025-0023}

\bibitem[Kat82]{Kat82}
A.~Katok,
\emph{Entropy and closed geodesics},
Ergodic Theory Dynam.\ Systems \textbf{2} (1982), no.~3--4, 339--365.
\url{https://doi.org/10.1017/S0143385700001656}

\bibitem[Kli74]{Kli74}
W.~Klingenberg,
\emph{Riemannian manifolds with geodesic flow of Anosov type},
Ann.\ of Math.\ (2) \textbf{99} (1974), no.~1, 1--13.
\url{https://doi.org/10.2307/1971011}

\bibitem[KP14]{KP14}
G.~Knieper and N.~Peyerimhoff,
\emph{Noncompact asymptotically harmonic manifolds},
arXiv:1307.0629v2 (2014); published as \emph{Geometric properties of rank one asymptotically harmonic manifolds}, J.\ Differential Geom.\ \textbf{100} (2015), no.~3, 507--532.
\url{https://doi.org/10.4310/jdg/1432842363}

\bibitem[LT10]{LT10}
A.~Lytchak and G.~Thorbergsson,
\emph{Curvature explosion in quotients and applications},
J.\ Differential Geom.\ \textbf{85} (2010), no.~1, 117--140.
\url{https://doi.org/10.4310/jdg/1284557927}

\bibitem[Man87]{Man87}
R.~Ma\~n\'e,
\emph{On a theorem of Klingenberg},
in \emph{Dynamical Systems and Bifurcation Theory},
Pitman Res.\ Notes Math.\ Ser.\ \textbf{160}, Longman, 1987, pp.~319--345.

\bibitem[Man79]{Man79}
A.~Manning,
\emph{Topological entropy for geodesic flows},
Ann.\ of Math.\ (2) \textbf{110} (1979), no.~3, 567--573.
\url{https://doi.org/10.2307/1971239}

\bibitem[Mos73]{Mos73}
G.~D.~Mostow,
\emph{Strong Rigidity of Locally Symmetric Spaces},
Annals of Mathematics Studies \textbf{78}, Princeton University Press, 1973.
\url{https://doi.org/10.1515/9781400881833}

\bibitem[Ope26]{Ope26}
OpenAI,
\emph{Entropy equality and local symmetry in negative curvature},
preprint, September 23, 2026, 66~pp.
\url{https://github.com/openai/math/blob/25d68c071b4859f800ddbe07a3d51f37830104d2/preprints/Entropy-equality-and-local-symmetry-in-negative-curvature-September-23-2026/paper.pdf}

\bibitem[PP90]{PP90}
W.~Parry and M.~Pollicott,
\emph{Zeta Functions and the Periodic Orbit Structure of Hyperbolic Dynamics},
Ast\'erisque \textbf{187--188}, Soci\'et\'e Math\'ematique de France, 1990.

\bibitem[PP94]{PP94}
G.~P.~Paternain and M.~Paternain,
\emph{On Anosov energy levels of convex Hamiltonian systems},
Math.\ Z.\ \textbf{217} (1994), 367--376.
\url{https://doi.org/10.1007/BF02571949}

\bibitem[Rat73]{Rat73}
M.~Ratner,
\emph{The central limit theorem for geodesic flows on $n$-dimensional manifolds of negative curvature},
Israel J.\ Math.\ \textbf{16} (1973), no.~2, 181--197.
\url{https://doi.org/10.1007/BF02757869}

\bibitem[Rua24]{Rua24}
Y.~Ruan,
\emph{The Cayley hyperbolic space and volume entropy rigidity},
Math.\ Z.\ \textbf{306} (2024), no.~1, Article~4; arXiv:2203.14418v1 (2022).
\url{https://doi.org/10.1007/s00209-023-03398-0}

\end{thebibliography}
\end{document}